\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage{hyperref}
\definecolor{navy}{HTML}{15334A}
\definecolor{sea}{HTML}{006660}
\definecolor{grey}{HTML}{466072}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,
pdftitle={When Does Approximation Save Space in DNNFs for Affine Systems?},pdfauthor={Nuutti Kuosa}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F_2}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\diff}{\mathbin{\triangle}}

\newcommand{\one}{\mathbf{1}}

\newcommand{\gaps}{\mathcal{G}}
\newcommand{\splits}{\mathcal{I}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\dd}{D}
\newcommand{\Prb}{\mathbb P}
\begin{document}
\thispagestyle{empty}
\noindent{\small\sffamily\color{sea}RESEARCH ARTICLE \hfill PREPRINT \enspace / \enspace 14 DECEMBER 2026}
\par\vspace{14pt}
\noindent{\sffamily\bfseries\color{navy}\LARGE When Does Approximation Save Space\\[3pt]
in DNNFs for Affine Systems?\par}
\vspace{7pt}\noindent{\sffamily\large Nuutti Kuosa\par}\vspace{7pt}
{\color{sea}\hrule height .85pt}
\vspace{6pt}
\begin{abstract}
\noindent
How much space can a DNNF save by approximating the solution set of a known nonempty binary affine system? We measure strong error $\eps$ by the size of the symmetric difference divided by the number of solutions. For fixed $\eps<1$, polynomial-size strong approximations and polynomial-size exact DNNFs are known to be equivalent for these targets. Given the equations and an approximating DNNF of size $S$, we construct in polynomial time an exact structured deterministic DNNF of size $O(S^{168/65})$. The bound is linear for deterministic circuits, circuits with binary products respecting a common variable tree, and circuits with at most one OR gate on each path. Two OR levels already allow a power saving. On an infinite family of sparse linear codes, such approximants have exponentially small one-sided error in the code length and one accepting trace per codeword, yet every exact DNNF has size at least $S^{1.028338}$. A separate family gives $S^{1.038512}$ for general approximants. Both families have positive rate and relative distance with very small guaranteed constants. Every sufficiently small competitor at fixed strong error below one must use many distinct coordinate splits and accept false positives in many ways on average. We also determine the worst-case cost ratio up to constants under a cap on traces per false positive.
\end{abstract}

\section{Introduction}

A decomposable negation normal form (DNNF) represents assignments by unions and by products on disjoint variables. A product can split the variables differently in different parts of the circuit. A union can accept the same word through several children. Can the two freedoms together buy a substantial saving if the circuit makes very few mistakes?

We study a known system $H,b$ and an approximating circuit accepting $A$. Put
\[
 C=\{x\in\F^n:Hx=b\},\qquad M=|C|>0,\qquad
 \frac{|A\diff C|}{M}\le\eps<1 .
\]
This is the uniform strong error of de Colnet and Mengel~\cite{CM20}. A circuit accepting nothing has error one regardless of how sparse $C$ is. Denote the minimum exact DNNF size by $D(C)$. Size counts gates including inputs, plus wires. Products are binary, and OR gates have arbitrary fan-in. Binarizing products costs at most a constant factor in this measure.

\paragraph{Exact representation and conversion.}
An exact circuit can be made structured and deterministic without increasing size in this model. We count the feasible pairs of partial syndromes at the internal vertices of a tree. Theorem~\ref{thm:exact} identifies the optimal product count. Appendix~\ref{sec:prices} also accounts for gates and wires. We do not assume an optimal tree can be found efficiently from the equations alone.

\begin{theorem}[Strong approximation]\label{thm:strong}
Given $H,b$ and a DNNF of size $S$ accepting $A$ with $|A\diff C|\le\eps M$ for some $0\le\eps<1$, one can construct a structured deterministic DNNF for $C$ of size
\[
            O\bigl(S^{168/65}/(1-\eps)\bigr).
\]
For a deterministic input, a structured input, or an input of OR depth at most one the bound is $O(S/(1-\eps))$. For the structured case we take binary products. The algorithm is deterministic and runs in time polynomial in the input length and the respective numerical size bound. It needs no value of $\eps$.
\end{theorem}

Here OR depth counts the maximum number of OR gates on a syntactic path. A common variable tree restricts products but permits overlapping unions. A deterministic circuit restricts unions but can use different variable trees.

\paragraph{A saving within a single circuit class.}
The next theorem compares a particular approximant with \emph{every} exact DNNF. Each row gives its own sequence of targets. For clarity write $S_0$ for the constructed size when comparing with a second approximant.

\begin{theorem}\label{t:main}
For each row of the following table there is an infinite family of binary linear codes $C$ of length $N$ with a parity-check matrix of row and column weights at most three. Both $\dim(C)/N$ and $d_{\min}(C)/N$ are bounded below by positive constants. There is a DNNF of size $S=2^{\Theta(N)}$ accepting $A$ with
\[
  C\subseteq A,\qquad
  |A\setminus C|/|C|\le 2^{-\Omega(N)},\qquad
  \dd(C)\ge S^\tau.
\]
Every codeword has exactly one accepting trace. The exact competitor is unrestricted.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Construction & Approximant & Exponent $\tau$\\
\midrule
II & Two OR levels, nondeterminism only at output & $1.028338$\\
I & General DNNF & $1.038512$\\
\bottomrule
\end{tabular}
\end{center}
These are the bounds for the default parameters. A second choice gives $1.028363$ in II and $1.038546$ in I on separate families. For each choice and construction, a randomized polynomial-time sampler of parity-check matrices has the stated properties with probability $1-o(1)$ as the size parameter tends to infinity.
\end{theorem}

\paragraph{What a successful competitor must do.}
Consider either sequence above, and any size-$S$ approximating circuit for its target, with error at most a fixed $\eps_0<1$. The accepted set may be different. Write $f=|A\setminus C|/M$. Choose any one trace per correctly accepted word. Among those testing all coordinates, let $J_*$ count distinct splits at a canonical vertex defined in Section~\ref{sec:sink}. Let $\overline B$ be the average number of accepting traces on a false positive, zero if none exist. Put $H_0=M2^{-9\xi}$ with the parameter $\xi$ of Section~\ref{sec:gap}. For every choice of traces, every fixed distinguished coordinate and every such competitor,
\begin{equation}\label{eq:headline}
 f\min\{J_*,\overline B\}\ge(1-\eps_0)^{3/2}\sqrt{H_0/S}-1,
 \qquad H_0\ge S_0^\tau\quad\text{for large instances}.
\end{equation}
In particular $S\le S_0^{1+o(1)}$ forces the left side to be at least $S_0^{(\tau-1)/2-o(1)}$. This is a restriction on how the circuit splits the actual code coordinates. See Corollary~\ref{cor:competitor}.

\paragraph{A second way to measure the saving.}
If at most $B$ accepting traces are allowed on each false positive, the worst possible ratio $D(C)/S$, over all lengths at fixed $B,\eps$, is
\[
                \Theta\bigl((1+B\eps)^2/(1-\eps)\bigr).
\]
The lower bound again permits at most one accepting trace on each true word. This result uses a different family and does not determine the optimal power of $S$ in Theorem~\ref{thm:strong}. See Appendix~\ref{sec:trace-sharp}.

\paragraph{Proof guide.}
Sections~\ref{sec:tree}--\ref{sec:errors} turn a trace into a tree and bound its cost. Sections~\ref{sec:structured-linear} and~\ref{sec:orlevels} cover the two syntactic restrictions. Section~\ref{sec:diversity} proves a weighted bound for a choice of traces and a stronger statement for codes with few disjoint subcodes. Section~\ref{sec:gap} builds the two sparse families and applies that statement. A reader interested primarily in the lower bound can go from Section~\ref{sec:tree} to Sections~\ref{sec:diversity} and~\ref{sec:gap}.

\subsection*{Prior work and scope of the results}

\paragraph{The qualitative question.}
De Colnet and Mengel~\cite[Theorem~4]{CM20} proved exponential lower bounds for strong deterministic approximations of certain linear codes. They raised the question of lower bounds without determinism in~\cite[Section~6]{CM20}. De Colnet~\cite[Section~2.5, Open Question~1, p.~62]{thesis} asked whether there is an infinite family of graphs for which strong approximations of the zero-charge Tseitin predicate at fixed error require DNNFs of size exponential in the number of edge variables. For the uniform distribution~\cite[Definition~34, p.~53]{thesis}, DannyExperiments~\cite[Theorem~1]{DE} proves this for every fixed $0\le\eps<1$ on a single family of simple cubic $3$-connected graphs, using the original edge variables.

The affine result of DannyExperiments~\cite[Theorem~2 and Section~4.3]{DE} applies to the full target class studied here. For families of nonempty binary affine codes and any fixed $\eps<1$, polynomial-size strong DNNF approximation is equivalent to code branchwidth $w=O(\log(n+1))$. Here $w$ is the minimum over variable trees of the largest cut value $\lambda(I)=\operatorname{rank} H_I+\operatorname{rank} H_{\bar I}-\operatorname{rank} H$. A supplied width-$w$ tree gives an exact structured deterministic DNNF of size $O(n2^{2w})$. Thus the qualitative equivalence between polynomial-size strong approximation and polynomial-size exact compilation follows from~\cite[Theorem~2 and Section~4.3]{DE}. We also recover the width characterization after Theorem~\ref{thm:exact} without assuming it in any of our proofs.

For a quantitative comparison, let $s$ count gates after binarizing ANDs, smoothing and padding the root as in~\cite[Section~3]{DE}. Write $p=|A\cap C|/M$, $f=|A\setminus C|/M$ and $\delta=1-\eps$. The ordinary lower bound in~\cite[Theorem~2]{DE} gives $2^w(p/s)^2\le p/s+f$. Since $p\ge\delta$ and $0\le f\le p-\delta\le p^2/(4\delta)$, we get $2^w\le(s+s^2/4)/\delta$.

A short extension makes this comparison constructive. Let $W$ be the minimum, over accepting traces of the normalized circuit, of the largest cut value of a gate scope on the trace. Compute this minimum bottom up on satisfiable gates. A leaf takes its own cut value. At an AND take the larger child value, at an OR the least value among satisfiable children, and in either case take the maximum with the gate's own cut value. Reconstructing only the nonempty scopes of a minimizing trace gives a variable tree of width at most $W$, so $w\le W$. For $n\ge1$ every accepting trace visits a gate of nonempty scope with cut value at least $W$. By the gate cover in~\cite[Sections~3 and 4.1]{DE}, one of these at most $s$ gate rectangles covers a fraction $u\ge p/s$ of $C$ and satisfies $2^W u^2\le u+f$. Hence $2^W\le(s+s^2/4)/\delta$ as well, and synthesis on the extracted tree gives size $O(ns^4/\delta^2)$.

Theorem~\ref{thm:strong} controls the sum of transition counts on a trace and gives size $O(S^{168/65}/\delta)$ in terms of the original circuit size $S$. We ask how large a saving is possible and whether a second OR level changes the answer.

\paragraph{Exact representation.}
After fixing the free coordinates, translate the affine target to a linear code. Forney's dimension formula~\cite{Fo03}, as stated in~\cite[eq.~(6)]{K1}, identifies $\log_2 h(I_v,J_v)$ with the local constraint dimension at each internal vertex of the minimal realization on a fixed tree $T$ with symbols at the leaves. This realization minimizes each local dimension~\cite[Corollary~3.5]{K1}. Hence $P(T)$ is the internal part of the total constraint cardinality $\kappa^{\rm tot}$~\cite[Sections~3 and 3.1]{K2}. Theorem~\ref{thm:exact} identifies $\min_T P(T)$ with the optimal AND count even for unstructured, nondeterministic exact DNNFs with binary products. Its lower bound specializes the reciprocal-content method of Jerrum and Snir~\cite[Theorem~3.3]{JS}. In their auxiliary polynomial for wrapped convolution~\cite[Section 4.2, pp.~886--887]{JS}, put $n=2$ and $t=m-1$ in their notation. The support polynomial then has one indeterminate per literal. Their multiplication lower bound $(t-1)n^2+n$ gives $4(m-2)+2$ for a single parity check on $m\ge2$ bits.

Korshunov~\cite[Sections~1.3 and 1.5, refs.~41, 43 and 44]{Korshunov} records work by Pulatov and Zdobnov on code distance and by Zdobnov on exact synthesis for linear codes in series--parallel contact networks without zero chains. The size measure for these networks counts contact occurrences. Our DNNFs allow shared subcircuits. Related methods include gate rectangles~\cite{BCMS}, adversarial cuts on proof trees~\cite{thesis,CM21}, and fixed-tree factors~\cite{BS}. For tree decision diagrams (TDDs), we use the child-pair size convention of~\cite[Section 3]{TDD}. We relate this convention to the canonical states below, after defining the tree cost. See also~\cite{FR} for an algebraic width measure. Appendix~\ref{sec:prices} compares arbitrary exact DNNFs with tree realizations for several simultaneous cost parameters.

\paragraph{Approximation and separation.}
Sauerhoff~\cite[Definitions~1.2 and 1.4]{MS} studies relative one-sided error for partitions into disjoint rectangles. \v{D}uri\v{s} et al.~\cite[Theorem~3 of the ECCC version]{DH} give randomized OBDDs for the complement of a linear code. Reversing the output gives a membership test with one-sided pointwise error. For a code of codimension $c$, a pointwise false-acceptance bound $\eta$ gives an upper bound of $\eta(2^c-1)$ on the expected relative false-positive mass over the random seed. If a fixed conjunction of affine tests accepts a superset $A$ of the code $C$, then $|A|/|C|$ is a power of two. Strong error below one therefore forces $A=C$. Separate multiplicities on the two classes of inputs also occur in communication complexity~\cite[Definition~2.9]{DG}. Blais and Tan~\cite[Theorem 6]{BT} give a parity DNF whose overlap is confined to false positives, as detailed in Appendix~\ref{sec:trace-sharp}. Parity itself has a linear exact DNNF. Other separations concern weak approximation of a nonaffine target~\cite{LC} or exact representations in different circuit classes~\cite{VP,MV}. Here the approximant and its exact competitor are both allowed general DNNF, and the target is linear.

\section{A tree cost for affine systems}\label{sec:tree}

A DNNF is a directed acyclic circuit with literals, constants, OR gates and AND gates. The \emph{scope} of a gate is the set of variables occurring below it. At each AND the child scopes are disjoint. A deterministic OR has pairwise disjoint sets of satisfying assignments on its scope. A circuit is deterministic if all its ORs are deterministic. Zero-input operations are represented by constants. Unary operations may be suppressed.

A variable tree is a rooted full binary tree with the variables as its leaves. A circuit is \emph{structured} if there is such a tree on which, for every AND, its two child scopes lie on opposite sides below some internal vertex. Unused variables are permitted. A variable of $C$ is essential precisely when its column in $H$ is nonzero. Put
\[
  U=\{i:H_i\ne0\},\qquad n_+=|U|.
\]
We will construct a tree on $U$. One may extend this tree to all variables without modifying the circuit, including by reinstating pruned leaves in a prescribed tree. A constant function has a constant-size representation. If $n_+\le1$, elimination gives a constant or a literal and we take the product cost to be zero. For the structural arguments we may assume $n_+\ge2$.

For $I\subseteq[n]$ let $H_I$ be the restriction to columns in $I$, and write
\[
 r(I)=\rk H_I,\qquad K_I=2^{|I|-r(I)},\qquad
 z_I=\frac{M}{K_I K_{\bar I}}=2^{r(I)+r(\bar I)-r([n])}.
\]
The partial syndrome of a local word $x_I$ is $H_Ix_I$. Each attainable syndrome has $K_I$ preimages. It is \emph{live} if it occurs in a word of $C$. Its complementary syndrome is forced by $b$. Counting pairs of matching local words shows that there are exactly $z_I$ live syndromes.

For disjoint $I,J$ let $R=[n]\setminus(I\cup J)$. Define
\begin{equation}\label{eq:h}
 h(I,J)=\frac{M}{K_IK_JK_R}
        =2^{r(I)+r(J)+r(R)-r([n])}.
\end{equation}
This is the number of live pairs of child syndromes. The label of the third part is determined by the other two. Each live pair occurs on exactly $M/h(I,J)$ full solutions. Each live parent syndrome has exactly $h(I,J)/z_{I\cup J}$ child pairs, since addition of the two syndrome spaces has equal-size fibres. Deleting zero columns from any of the three parts does not alter the rank exponent.

For a tree $T$ on $U$, let $I_v,J_v$ be the child leaf sets of an internal vertex $v$. Define
\[
                P(T)=\sum_{v\text{ internal}}h(I_v,J_v).
\]

\paragraph{Relation to canonical tree decision diagrams.}
On the essential variables, two extendible assignments on a subtree induce the same residual function precisely when their partial syndromes agree. Indeed, each residual requires one complementary syndrome, and distinct live syndromes have disjoint nonempty sets of completions. Thus the canonical states described in~\cite[Section 5, Lemma 8 and Theorems 9--10]{TDD} correspond to live syndromes. At a tree vertex with child sets $I,J$ the ordered pair $(s_I,s_J)$ occurs precisely when $b-s_I-s_J$ is attainable on the exterior. It occurs in the state for $s_I+s_J$. Each such pair accounts for $K_IK_JK_R$ solutions in the full relation, so summing the child-pair counts over the tree gives $P(T)$. Theorem~\ref{thm:exact} below lower-bounds the product count of an arbitrary exact DNNF by the minimum of this quantity over trees.

\begin{lemma}[Synthesis]\label{lem:synth}
On a given tree $T$ there is a structured deterministic DNNF for $C$ with exactly $P(T)$ AND gates and size at most $1+2n_++5P(T)$. It can be built in time polynomial in the input length and $P(T)$.
\end{lemma}
\begin{proof}
At a leaf use the literal for each live bit value. A nonzero column distinguishes the two possible values. For each live child pair use one AND of the child gates. For a live parent syndrome, take the OR of the pairs adding to that label, omitting a unary OR. Distinct pairs disagree at some child, so this OR is deterministic. Induction shows that each state accepts exactly the words with its stated label. The root has the single live syndrome $b$.

There are at most $2n_+$ literals, $P(T)$ products, at most $P(T)$ ORs, and at most $3P(T)$ wires. To enumerate the pairs, find a solution $c$ and a basis for $\ker H$. Apply $x\mapsto(H_{I_v}x_{I_v},H_{J_v}x_{J_v})$ to $c$ and the basis. Reduce the image directions to a basis and enumerate the resulting affine space. Its cardinality is exactly $h(I_v,J_v)$.
\end{proof}

For example, for the constraint $x_1+x_2+x_3+x_4=0$, a tree joining two pairs has four transitions at each pair and two at the root. This gives ten AND gates. The corresponding number of live states at the three internal nodes is only five.

\section{Extracting a tree from a circuit}\label{sec:extract}

An accepting trace for a word follows one satisfied child at each OR and both children at each AND. We unfold the directed acyclic graph, distinguishing choices at each occurrence and tagging OR wires. A gate of nonempty scope occurs at most once in a trace. Two occurrences would diverge at an AND whose two child scopes both contain that scope.

\subsection{The exact case}

\begin{theorem}[Exact product count]\label{thm:exact}
Among exact DNNFs for a nonempty binary affine relation with all products binary, the minimum number of AND gates is $\min_T P(T)$. The minimum is attained by a structured deterministic DNNF. Given an exact DNNF and the equations, a tree with no larger product count can be extracted in polynomial time.
\end{theorem}
\begin{proof}
Fix the free variables arbitrarily. Propagate constants, suppress unary gates and discard gates unreachable from the output. In particular, remove unsatisfiable alternatives. Satisfiability is computed bottom up since AND siblings have disjoint scopes. When replacing an operation by one surviving input, redirect its incoming wires to that input. These steps preserve the restricted function and cannot increase the number of products, binary OR operations, gates or wires. The resulting circuit is exact on $U$. In this proof we restrict $C$ accordingly, which preserves the ranks in~\eqref{eq:h}. Every accepting trace tests every bit. Flipping an omitted bit would preserve the trace but violate the equation. No bit can be tested twice by decomposability.

Every remaining gate occurs on some accepting trace. Indeed, a local model can be extended along a path to the root by choosing models of the satisfiable AND siblings on disjoint scopes. Consequently every child of a live OR has the same scope as its parent. A smaller child would allow a trace omitting a bit. Suppressing ORs in an accepting trace therefore gives a tree on $U$ whose splits agree with the corresponding gate scopes.

All local models at a gate have one syndrome. Fix an accepting context through the gate and replace its local word by any other local model. This preserves acceptance because the exterior AND siblings avoid the scope. The fixed exterior forces the syndrome. Thus at a product with split $(I,J)$, both child labels are fixed. At most $M/h(I,J)$ words can use this product, with $M$ taken on the restricted ground set.

Select one trace for each word of $C$, and draw the word uniformly. The expected contribution of each product to $P(T)$ is at most one. Hence some trace has cost at most the input product count. Lemma~\ref{lem:synth} gives the reverse inequality. The minimization procedure below gives the algorithmic assertion.
\end{proof}

\paragraph{Comparison with branchwidth.}
Assume $n_+\ge2$. Pruning the zero columns and suppressing unary vertices preserves the values of the surviving cuts. Conversely, reattaching zero columns introduces only copies of old cut values or cuts of value zero. Thus we can compute the width $w$ of the introduction on trees over $U$. At each internal vertex the live pairs project onto both sets of live child syndromes, so
\[
  \max\{z_I,z_J\}\le h(I,J)\le z_Iz_J,\qquad z_I=2^{\lambda(I)}.
\]
Every edge leads to a child, possibly a leaf. Applying the lower bound at the parent of a widest edge in any tree and the upper bound at all internal vertices of a width-$w$ tree gives
\[
             2^w\le\min_T P(T)\le(n_+-1)4^w.
\]
For $n_+\le1$ the width and product cost are both zero, and a constant or a literal suffices. Hence Theorems~\ref{thm:strong} and~\ref{thm:exact} with Lemma~\ref{lem:synth} recover the characterization of~\cite{DE}. For families of nonempty binary affine systems at fixed strong error below one, polynomial-size strong approximation, polynomial-size exact representation and $w=O(\log(n+1))$ are equivalent.

\subsection{Missing variables and the trace algorithm}

For an inexact circuit an OR wire $f$ from parent $g$ to child $j$ can omit variables. Its \emph{gap} is $D_f=\operatorname{scope}(g)\setminus\operatorname{scope}(j)$. Include a virtual wire from the full ground set to the output. Complete a trace by adjoining a fixed binary tree for each gap as the sibling of the chosen child. Suppress empty branches and unary nodes. The resulting tree covers all variables exactly once. Prune leaves outside $U$ and suppress unary nodes again.

Call the surviving splits from original ANDs and from gap attachments \emph{named splits}. Their names are the original gate or wire. A split inside a gap tree is counted separately. A surviving name and any nonempty gap location occur at most once in a trace. Their unpruned scopes are fixed by the syntax. Let $s=S+1$, allowing for the virtual wire. At most $s$ names and at most $s$ nonempty gap locations are possible over all traces.

\begin{lemma}[Gap trees]\label{lem:gaps}
For a gap $D$ of rank $r=r(D)$ one can fix a tree whose internal cost after pruning is at most $4|D\cap U|+2\cdot 4^r$. The choices can be made in polynomial time.
\end{lemma}
\begin{proof}
Group the active positions of $D$ by equal columns. Within a group both child ranks are at most one, so each split costs at most four by~\eqref{eq:h}. There are at most $2^r$ groups. Join them one at a time, always using a single group as one child. Each such join costs at most $2^{1+r}$. Free coordinates can be joined in a separate subtree that disappears on pruning.
\end{proof}

\paragraph{Dynamic program.}
Compute the full syntactic scopes and satisfiability bottom up. Ignore unsatisfiable choices when optimizing, while keeping their contribution to the original scopes. An unsatisfiable gate has infinite cost and a satisfiable leaf has cost zero. At an AND add the two finite child costs and the split cost~\eqref{eq:h}, taking the latter to be zero if either active side is empty. At an OR minimize, over the satisfiable alternatives, the sum of the child cost, its fixed internal gap cost and the cost of the attachment if both active sides are nonempty. Apply the same rule to the virtual wire.

Each choice is feasible. AND siblings can be combined on disjoint scopes, and missing bits at an OR can be chosen freely. The resulting value is the minimum $P(T)$ over completed, pruned accepting traces. All ranks are polynomial-time computable. Each tree has at most $n_+-1$ internal vertices, and all costs have polynomial bit length. Store minimizing choices and reconstruct only nonempty active subtrees, so that even a repeatedly shared empty-scope subcircuit need not be unfolded. The final synthesis uses Lemma~\ref{lem:synth}.

\section{Recompilation with errors}\label{sec:errors}

Let $L=|A\cap C|>0$ and $a=|A|$. Define the recall $p=L/M$ and the precision $\theta=L/a$. For $x\in A$ let $t(x)$ be the number of accepting unfolded traces, and let
\[
  \mu=\frac1a\sum_{x\in A}t(x),\qquad
  F_*=\sum_{x\in A\setminus C}t(x).
\]
Thus $\mu$ is the average number of accepting traces per accepted word. In particular $\mu=1$ for deterministic input.

\begin{theorem}[Positive overlap]\label{thm:overlap}
Given $H,b$ and a DNNF accepting $A$ with $L>0$, the trace algorithm constructs an exact structured deterministic DNNF for $C$ of size
\begin{equation}\label{eq:overlap}
 O\left(1+n_++\frac{S}{p\theta^2}\min\{S^{103/65},\mu^2\}\right).
\end{equation}
In the term with $\mu^2$, the factor $\mu^2/\theta^2$ can be replaced by $(1+F_*/L)^2$. The algorithm requires none of these overlap or multiplicity parameters.
\end{theorem}

We give a short proof with $S^2$ in place of $S^{103/65}$, followed by the multiplicity bound. Appendix~\ref{sec:entropy-upper} sharpens the first estimate to the stated exponent using the same trace algorithm.

\subsection{The cubic estimate for arbitrary DNNFs}

DannyExperiments~\cite[Sections 2 and 4.1]{DE} bounds true coverage in a two-factor rectangle. In our notation the bound is $|Q\cap C|^2\le K_I K_{\bar I}|Q|$. The three-factor version below charges the transition at a binary product, with the exterior as the third block.

\begin{lemma}[Three factors]\label{lem:holder}
For any partition into three blocks $I,J,R$, including possibly an empty block, and any Cartesian product $Q=Q_I\times Q_J\times Q_R$,
\begin{equation}\label{eq:holder}
              |Q\cap C|\le (M/h(I,J))^{1/3}|Q|^{2/3}.
\end{equation}
\end{lemma}
\begin{proof}
For each pair of assignments from $Q_J$ and $Q_R$ there are at most $K_I$ completions in $Q_I$, because the pair fixes the remaining syndrome. Hence
\[
 |Q\cap C|\le K_I |Q_J|\,|Q_R|.
\]
Multiply the three cyclic estimates. This gives
$|Q\cap C|^3\le K_I K_J K_R |Q|^2=(M/h(I,J))|Q|^2$.
\end{proof}

For each true positive choose any one accepting trace. Sample a true positive uniformly. Each named split $i$ has a product $Q_i\subseteq A$ containing every word whose selected trace uses that name. To construct it, take the two full unpruned child scopes and their complement. Use the sets of all local models of the two children, allowing every assignment to a gap child. For the third factor use the union of exterior assignments from all accepting contexts through the name. For any one such exterior, arbitrary local replacements preserve the chosen accepting context. At an AND the two children are independent, and at an OR attachment the gap is free. The earlier AND siblings avoid both blocks. The new word may use a different selected trace, but it belongs to $A$.

Let $h_i$ be the table size of the split. Pruning free variables does not change $h_i$. By Lemma~\ref{lem:holder} and $|Q_i|\le a$,
\[
 \Pr[i\text{ used}]\le \frac{(M/h_i)^{1/3}a^{2/3}}{L}
                    =\frac{h_i^{-1/3}}{(p\theta^2)^{1/3}}.
\]
Likewise the set of words with some trace through a gap wire $f$ is a cylinder in $A$ free on $D_f$. For a fixed exterior, at most a fraction $2^{-r(D_f)}$ of the free words satisfy the equations. Thus
\[
 \Pr[f\text{ used}]\le \frac{2^{-r(D_f)}}{\theta}.
\]
Write $\splits$ and $\gaps$ for the names and nonempty gap locations used in the sampled trace. Set
\[
 X=\sum_{i\in\splits} h_i^{1/3},\qquad
 Y=\sum_{f\in\gaps}2^{r(D_f)},\qquad \eta=p\theta^2 .
\]
Linearity of expectation gives $\E[\eta^{1/3}X+\theta Y]\le 2s$. Choose one trace for which this sum is at most $2s$. On this trace every variable appears in at most one gap. Lemma~\ref{lem:gaps} yields
\begin{equation}\label{eq:cubic}
 P(T)\le X^3+4n_++2Y^2
       \le 4n_++8s^3/\eta+8s^2/\theta^2.
\end{equation}
The trace is chosen before taking powers. This gives the cubic bound without a disjoint cover or any bound on trace multiplicity.

\subsection{Accounting for false-positive traces}

The next argument groups computations rather than distinct assignments. This distinction allows overlapping OR alternatives throughout the construction. At a gate $g$, consider all pairs consisting of a local model and an accepting trace at $g$. Their labels are the partial syndromes of their local models. Fix a power of two $m\ge2$.

\begin{lemma}[Grouping traces]\label{lem:packets}
At each gate the pairs can be partitioned into groups of $m$ pairs with pairwise distinct labels and a remainder supported on fewer than $m$ labels. The partitions can be chosen so that a surviving pair uses only surviving child pairs. Every gap in a surviving root trace has $2^{r(D)}<m$.
\end{lemma}
\begin{proof}
At a leaf retain all pairs, grouping whenever $m$ distinct labels are available. At an AND, pairs are a Cartesian product of the two families of child pairs. For every fixed right pair, lift each left group by that right pair. Then lift each right group by each remaining left pair. The two operations remove disjoint sets. Translation by a fixed label preserves distinctness. What remains is the product of the child remainders.

An OR is a disjoint union tagged by the chosen wire, even if one word satisfies several alternatives. The contribution from a wire is the product of its child's pairs and the full set of assignments to its gap. On a gap $D$, each of the $2^{r(D)}$ attainable labels has exactly $2^{|D|-r(D)}$ preimages. If the number of labels $2^{r(D)}$ is at least $m$, then $m$ divides it. Partition the labels into batches of $m$ and group one word per label in each batch repeatedly until all words are used. Otherwise keep the gap words. Apply the product rule to each wire, pool the surviving pairs with their tags, and apply the same extension rule above the output.

After every operation, repeatedly remove one pair of each of $m$ distinct remaining labels while possible. This leaves fewer than $m$ labels. A removed child pair cannot return, and a gap with no survivors cannot occur in a surviving trace.
\end{proof}

Use the least power of two $m\ge\max\{2,1+2F_*/L\}$. At the output every discarded group contains at most one true pair, since only label $b$ is true. Each discarded true pair therefore accounts for at least $m-1$ distinct false pairs. At most $F_* /(m-1)\le L/2$ true pairs are lost. Losing all traces of a true word costs at least one such pair. Consequently at least $L/2$ distinct true words have a surviving trace.

For each of those words choose one surviving trace, and sample the word uniformly. At a named split, each child label belongs to a fixed set of fewer than $m$ possibilities, even at a gap attachment. The pair forces the exterior label. By~\eqref{eq:h}, at most $m^2 M/h_i$ full solutions use this split on the chosen traces. Its expected contribution to $P(T)$ is therefore at most $2m^2/p$. On every surviving trace the internal gap cost is at most $4n_++2sm^2$. Thus
\begin{equation}\label{eq:packets}
                   \E P(T)\le 4n_++2sm^2+2sm^2/p .
\end{equation}
In particular some trace attains at most this cost. Since $m=O(1+F_*/L)$ and $1+F_*/L\le\mu/\theta$, this proves the second estimate.

\begin{proof}[Conclusion of Theorem~\ref{thm:overlap}]
The trace algorithm of Section~\ref{sec:extract} does at least as well as the witnesses in~\eqref{eq:cubic} and~\eqref{eq:packets}. Lemma~\ref{lem:synth} yields~\eqref{eq:overlap} with $S^2$ replacing $S^{103/65}$. Theorem~\ref{thm:entropy-recompile} supplies the $S^{103/65}$ term independently. The algorithm never has to count unfolded computations or form groups.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strong}]
The identity $|A\diff C|=M+a-2L$ implies $2L-a\ge(1-\eps)M>0$. Hence $p\ge1-\eps$ and $\theta>1/2$. Every essential bit must occur in the input circuit. Otherwise flipping that bit injects true positives into false positives, contradicting $2L>a$. Thus $n_+\le S$. Apply Theorem~\ref{thm:overlap} and use $\mu=1$ for deterministic input. The structured case follows independently from Theorem~\ref{thm:structured-linear}. Before synthesis, compare the cost of the minimum trace tree with that of a respecting tree if one is found by the procedure in Section~\ref{sec:structured-linear}. Use the cheaper tree. Also compare the tree from Proposition~\ref{prop:and-types} when the OR depth is at most one. No determinism test is needed. The dynamic program and output enumeration give the stated runtime.
\end{proof}

\paragraph{The scale of the error.}
We next give a linear bound for arbitrary inputs when there are sufficiently few distinct false positives. Let $F=|A\setminus C|$ and $\alpha=F/M$. For every input with $L>0$ the same algorithm gives size
\begin{equation}\label{eq:small}
         O\left(1+n_++S/p+\alpha^2(S/p)^3\right).
\end{equation}
For $F=0$ this follows from~\eqref{eq:packets} with $m=2$. Otherwise, sample one true positive uniformly with a fixed accepting trace. At a named split, $t=|Q_i\cap C|$ satisfies $t^3\le (M/h_i)(t+F)^2$ by Lemma~\ref{lem:holder}. If $t\ge F$ this gives $t\le4M/h_i$. Otherwise $t\le(4MF^2/h_i)^{1/3}$. Thus for
\[
 c_i=\min\{h_i,h_i^{1/3}\alpha^{-2/3}\}
 \quad\text{we have}\quad
 c_i\Pr[i\text{ used}]\le 4/p,\qquad h_i\le c_i+\alpha^2 c_i^3.
\]
At a gap of rank $d>0$, the cylinder through its wire contains at most $F/(2^d-1)$ true words. Therefore its probability of use times $2^d/\alpha$ is at most $2/p$. Rank-zero gaps disappear on pruning. By linearity of expectation one trace has the sum of its $c_i$ and its positive-rank gap charges $2^d/\alpha$ at most $6(S+1)/p$. Bound the sum of cubes by the cube of the sum, and apply Lemma~\ref{lem:gaps} to the gap charges. This proves~\eqref{eq:small}.

Under strong error $\eps<1$ we have $\alpha\le p-1+\eps\le p\eps$, and hence the size is $O(S(1+\eps^2 S^2)/(1-\eps))$. In particular the conversion is linear if $\eps=O(1/S)$ and $S$ tends to infinity.

\begin{corollary}\label{cor:transfer}
Let $D(C)$ be the minimum exact DNNF size. For every fixed $\eps<1$, any strong $\eps$-approximating DNNF has size $\Omega_\eps(D(C)^{65/168})$. For deterministic or structured input the lower bound is $\Omega_\eps(D(C))$. In particular, a lower bound $2^{\Omega(k)}$ transfers to arbitrary strong approximations at fixed error with the same order of the exponent.
\end{corollary}
\begin{proof}
Every structured deterministic DNNF is a DNNF. Apply Theorem~\ref{thm:strong} to a minimum strong approximant in the respective class and rearrange.
\end{proof}

An OR gate of fan-in $d\ge2$ can be replaced by $d-1$ binary OR gates, at linear total cost under our wire-inclusive size measure. This lets us apply exact lower bounds stated for binary circuits. For a satisfiable Tseitin system on a loopless graph $G$, take $H$ to be its binary vertex-edge incidence matrix and $b$ its charge vector. Corollary~\ref{cor:transfer} and the exact lower bound of Itsykson, Riazanov and Smirnov~\cite[Theorem~4.1]{IRS} give $2^{\Omega(\operatorname{tw}(G))}$ for strong DNNF approximations at fixed $\eps<1$.

The same exponential order follows from~\cite[Theorem~2]{DE}. For treewidth at least two, choose a $2$-connected block of the underlying simple graph of maximum treewidth. Its cycle matroid is a restriction of the column matroid of $H$, so its branchwidth is at most $w+1$ in the convention that adds one to $\lambda$. By Mazoit and Thomass\'e~\cite{MT} this is the graph branchwidth of the block. The comparison with treewidth~\cite[Theorem~2.11]{IRS} gives $\operatorname{tw}(G)=O(w+1)$. Every edge variable must occur in the approximant, since flipping an omitted variable would inject true positives into false positives. Thus $|E(G)|\le S$, and smoothing each wire and padding the root cost $O(S^2)$ gates in total. The normalized bound $2^{\Omega_\eps(w)}$ from~\cite{DE} therefore gives $S=2^{\Omega_\eps(\operatorname{tw}(G))}$.

On bounded-degree expanders with zero charges the exponent is linear in the number of edge variables, recovering the conclusion of DannyExperiments~\cite[Theorem 1]{DE} on the cubic $3$-connected family of linear treewidth used there. For this application the earlier bound of de Colnet and Mengel~\cite[Lemma 13]{CM21} for complete DNNFs on connected graphs of bounded degree already suffices. Here every exact accepting trace tests every edge variable, and Section~\ref{sec:extract} gives completeness after simplification.

\section{When the input respects one variable tree}
\label{sec:structured-linear}

DannyExperiments~\cite[Section~4.2]{DE} combines a fixed-cut cover~\cite{PD,BCMS} with sampling from matching syndrome classes to bound the number of live states across a single edge. With $p,f,\delta$ as in the introduction, that bound gives
\[
  2^{\lambda(I)}\le S(p+2f)/p^2
  \le S(3p-2\delta)/p^2\le 9S/(8\delta)
\]
at every cut of the given tree, where the last step uses $(3p-4\delta)^2\ge0$. Width-based synthesis thus gives size $O(nS^2/\delta^2)$. To obtain $O(S/\delta)$ we bound the sum of transition counts over the tree. We sample in three blocks, charge the surviving cells to products at a specified vertex, and account separately for traces that skip variables.

Let $A$ be the set accepted by a structured DNNF. Its OR gates may overlap
arbitrarily. Take binary products and let $\mathcal V$ be any variable tree
the circuit respects. For $C=\{x:Hx=b\}\ne\varnothing$ put
\[
 M=|C|,\quad L=|A\cap C|,\quad F=|A\setminus C|,\quad
 \delta=(L-F)/M .
\]
Then $\delta=1-|A\triangle C|/M$. As before, $U$ is the set of nonzero
columns, $n_+=|U|$, and $P(T)$ is the sum of the numbers of live child
pairs on a tree $T$.

\begin{theorem}[Linear conversion for one variable tree]
\label{thm:structured-linear}
Assume $\delta>0$. Prune the leaves outside $U$ from $\mathcal V$ and
suppress unary vertices, obtaining $T$. If the circuit has $s_\land$
binary AND gates, then
\[
                P(T)\le 4s_\land/\delta+4\max(0,n_+-1).
\]
In particular a size-$S$ structured DNNF of strong error at most
$\varepsilon<1$ can be converted to an exact structured deterministic DNNF
of size $O(S/(1-\varepsilon))$, respecting the same variable tree.
No smoothness or determinism is required of the input.
\end{theorem}

\begin{proof}
It suffices to treat $n_+\ge2$. For a surviving internal vertex of the
original tree let $I,J$ be the full leaf sets of its two children and
$R$ the complement. Both $H_I$ and $H_J$ have positive rank. Pruning zero
columns leaves $h(I,J)$ unchanged. Let $q$ count the AND gates whose
two nonempty child scopes are on opposite sides at this vertex. Such a
gate determines this vertex uniquely, as the least common ancestor of
any one variable from each child.

Fix an accepting trace for a word of $A$. If it tests a variable in
each of $I,J$, the least common ancestor of these literal occurrences in
the trace is a gate counted by $q$. Each such gate has a Cartesian product
$Q_I\times Q_J\times Q_R\subseteq A$ containing every word whose trace goes
through that gate. Use all models of its two children, freely extended
to $I$ and $J$, and the union of the exterior models of all accepting
contexts through the gate. Indeed, each ancestor AND on such a path
splits strictly above the vertex in question, so all its other child
variables are in $R$. Alternative choices at OR gates impose no further
constraint. If the trace does not test a variable on one side at all, its
word stays in $A$ under arbitrary changes on that entire side. Thus each
accepted word either belongs to one of the $q$ products or is free on
$I$ or $J$ with the other blocks held fixed.

For each of the three blocks independently select a uniformly random
representative of each attainable local syndrome from its fibre. Restrict
to the grid of these representatives, identifying each representative
with its label. Each word survives with probability
$1/(K_IK_JK_R)=h(I,J)/M$. Write $t,f$ for the numbers of true and false
accepted points on this grid. We have
\[
                         \mathbb E(t-f)=\delta h(I,J).
\]
Every accepted point still satisfies the preceding product or freedom
alternative. On the grid, a change to any one label of a true point
produces a false point. Conversely a false point has at most one true
neighbour in each coordinate direction, since the other two labels
determine the required label.

If both child ranks are at least two, use only neighbours along $I$ and $J$. Every false point has at most two true neighbours in these directions. Thus there are at most $f$ true points with at least two accepted false neighbours. The remaining true points cannot be free on either side. Each is in a product whose two child label sets have sizes adding to at most three, since each alternative label yields a distinct false neighbour. Such a product has at most two true points, one per child pair. This proves $t-f\le2q$.

If the rank of $H_I$ is one and that of $H_J$ is at least two, let
$d$ be the unique nonzero label on $I$. Each true point free on $I$
is charged to its neighbour with the other $I$-label. These false
points are distinct and have total syndrome $b+d$. For all remaining
true points use only neighbours along $J$ whose total syndrome differs
from $b+d$. Each such false point can pay for at most one true point.
Every true point free on $J$ has such a neighbour, as does each true
point in a product with at least three $J$-labels. Remaining products
have at most two labels on each child, hence at most four true points.
This proves $t-f\le4q$. The case with $I,J$ interchanged is identical.

If both child ranks are one, $h(I,J)\le4$ directly. In all other cases
taking expectations gives $\delta h(I,J)\le4q$. Summing over the
surviving vertices proves the displayed bound. Finally, $n_+\le S$,
since omitting an essential variable from the entire circuit would
inject true positives into false positives by flipping it. The usual
synthesis on $T$ respects the original variable tree after reattaching
unused leaves and has the claimed size.
\end{proof}

\paragraph{Recovering a tree.}
The input need not include its variable tree. For at least two variables we use the rooted-triple construction BUILD of Aho et al.~\cite{AS} with a root condition for empty scopes. A triple $ab\mid c$ requires the least common ancestor of $a,b$ to be strictly below that of $a,c$. For a product with nonempty child scopes $I,J$ impose every such triple with distinct $a,b$ in $I$ and $c$ in $J$, and conversely. This is equivalent to separation at the least common ancestor of $I\cup J$. Indeed if one side met both branches, two leaves of that side would have this ancestor and the required strict inequality would be impossible.

On a recursive subset of variables keep the triples it contains and join $a,b$ for each retained $ab\mid c$. At the top call only, for a product with one empty child add a star joining all variables of the other child. This forces that scope to lie on one side of the root, a necessary and sufficient condition for that product. Two empty children impose no constraint. A singleton is a leaf. On more than one variable, a connected graph signals failure since no edge can cross the root split of a compatible tree. Otherwise recurse on the components and join their resulting trees by any binary tree. Every solution restricts to a solution of each recursive instance. Conversely a triple spanning components has $a,b$ in one component and $c$ outside, so any such assembly respects it. Top-level stars are respected automatically. This proves correctness in both directions. There are $O(Sn^3)$ triples and at most $2n-1$ recursive calls, giving $O(Sn^4)$ time even by rescanning the list. The constant and one-variable target cases need no tree search.

\section{How many OR levels are needed?}\label{sec:orlevels}

Define \emph{OR depth} as the maximum number of OR gates on a syntactic path from the output to an input. An OR may have unbounded fan-in. Binary products are assumed. The distinction between one and two OR levels is sharp.

Under the hypotheses of Theorem~\ref{thm:strong}, OR depth one permits size $O(S/(1-\eps))$. Construction II in Theorem~\ref{t:main} shows why allowing a second level changes the conclusion.

\subsection{Projecting to distinct columns}

We give a quantitative bound that also applies to circuits of greater depth. Among the AND gates having an OR ancestor let $b_j$ count those with exactly $j$ children containing an OR in their subcircuits, counting a child that is itself an OR. The following proposition proves the linear upper bound, since $b_1=b_2=0$ at OR depth one.

\begin{proposition}\label{prop:and-types}
With the hypotheses of Theorem~\ref{thm:strong}, an exact structured deterministic DNNF can be constructed of size
\[
             O\left(\frac{S+b_1^2+b_2^{168/65}}{1-\eps}\right).
\]
\end{proposition}
\begin{proof}
Write $a=|A|$, $L=|A\cap C|$, $p=L/M$, $\theta=L/a>1/2$. Choose one trace per true positive and a set $R_0$ of one representative per distinct nonzero column of $H$. For every pair $(x,j)$ where the trace of $x$ omits representative $j$, the word $x+e_j$ is a false positive, where $e_j$ is the $j$th unit vector. The map is injective on pairs, since the syndrome of the image determines the column and hence the representative. There are fewer than $L$ pairs. More than half the selected traces omit at most one representative.

If $b_2=0$, sample uniformly from all true positives whose chosen trace omits at most one representative. The first three cases below suffice and have no entropy prerequisite. In particular this covers OR depth one using just the first two cases. If $b_2>0$, use the function $V$ of Appendix~\ref{sec:entropy-upper}. In this case at most $L/4$ true positives have $V(x)>4/\theta$. Sample uniformly from the at least $L/4$ remaining true positives whose trace omits at most one representative. We first estimate the split costs $h_g$ on the \emph{original} child scopes of binary products, before projection. Use the first applicable case in the list, counting a child that is itself an OR as containing an OR.

\begin{itemize}
\item A reachable product with no OR ancestor occurs on every trace. Its three-factor product from Section~\ref{sec:errors} is all of $A$. Lemma~\ref{lem:holder} gives $h_g\le1/(p\theta^2)\le4/p$.
\item A product with no OR below it has a single local pattern if satisfiable. With child scopes $I,J$ and exterior $R$, at most $K_R\le M/h_g$ true words use it. Its sampling probability is at most $4/(ph_g)$.
\item If exactly one child has no OR below it, that child fixes a pattern on, say, $I$. In the product through this gate every word on the other child $J$ admits at most $K_R$ true completions in $R$, and conversely every word on $R$ admits at most $K_J$ on $J$. Taking the geometric mean of these two counts bounds the number of true uses by $\sqrt{aK_JK_R}\le\sqrt{a M/h_g}$. The probability is $O((p h_g)^{-1/2})$.
\item For the $b_2$ remaining products let $B'$ be the sampling set and put
$B_4=\{x\in A\cap C:V(x)\le 4/\theta\}$. Then $B'\subseteq B_4$ and $|B'|\ge L/4$.
Apply the cutoff variant at the end of the proof of Lemma~\ref{lem:entropy-box} with $\kappa=4$ to the product $Q$ through the gate. This gives
\[
 \Pr[g\text{ used}]\le\frac{|B_4\cap Q|}{|B'|}
 \le\frac4\theta\left(\frac4\theta\right)^{9/56}
 \left(\frac{p h_g}{\theta}\right)^{-65/168}
 =O((p h_g)^{-65/168}),
\]
since $\theta>1/2$.
\end{itemize}

Consequently some sampled trace has total cost $O((S+b_1^2+b_2^{168/65})/p)$ on the used products with nonempty child scopes. Indeed the expected sum of $p h_g$ for the first two classes is $O(S)$, that of $(p h_g)^{1/2}$ for the third is $O(b_1)$, and that of $(p h_g)^{65/168}$ for the fourth is $O(b_2)$. Divide each sum by its respective count bound, omitting empty classes, and add. On a trace with bounded normalized sum, take the indicated powers of the sums to obtain the claim.

Retain only tested representatives on this trace. Suppress empty branches and unary vertices. If one representative was omitted, attach it as a new leaf at the root, using the single leaf alone if necessary. At an old surviving split, each projected child is contained in its original scope. The new exterior is contained in the old exterior together with at most the one omitted representative. The total rank on $R_0$ is unchanged. Hence~\eqref{eq:h} shows that the projected split costs at most $2h_g$. The new root costs at most two. Expand each representative into any tree on its full class of equal columns. This preserves the ranks at the old splits and adds at most $4n_+$ by the proof of Lemma~\ref{lem:gaps}.

The algorithm can find a tree at least as cheap. Try omitting each single representative and also try omitting none. For the retained set, require that all its variables lie in the output scope. Use the trace dynamic program with scopes intersected with that set, excluding OR choices that lose a retained variable of the parent scope. Keep the original scopes and exclude all originally unsatisfiable gates. For each trial, also assign infinite cost to an OR with no finite allowed alternative and to any AND with an infinite-cost child. Ignore trials with infinite output cost. Each of the at most $n+1$ passes uses polynomially many rank computations and additions on numbers of polynomial bit length. All allowed traces are complete on the retained set, so there is no internal gap charge. Price each projected split on $R_0$, allowing for the omitted representative in the exterior. Attach the omitted leaf if needed, expand the parallel classes and synthesize for the original equations. The cases $|R_0|\le1$ follow directly by the same expansion. This proves the bound since $p\ge1-\eps$ and $n_+\le S$.
\end{proof}

\section{How many different splits must a small circuit use?}\label{sec:diversity}

The fixed-tree result concerns the syntax of a whole circuit. A more permissive test asks whether we can choose just one proof of each correctly accepted word so that the resulting trees come from a short list. Different trees may share an arbitrary part of the circuit. We first give a counting argument that charges each product gate only once.

\subsection{One split, with a local error budget}

Choose a set $U_0$ of representatives, one variable from each distinct nonzero column of $H$. We have $\rk H_{U_0}=\rk H$. For an unordered pair $v=\{I,J\}$ of nonempty disjoint subsets of $U_0$, put $R=U_0\setminus(I\cup J)$ and
\[
 h_v=2^{r(I)+r(J)+r(R)-\rk H},\qquad
 w_f(x)=\frac{x^3}{(x+f)^2}\quad(x>0),\qquad w_f(0)=0\quad(f\ge0).
\]
Here $R$ is the exterior, distinguished from the two children. Neither the order of the children nor the names of the gates enter the split. The names of the coordinates do.

\begin{lemma}[One split]\label{lem:local-grid}
Consider any $q_v$ binary AND gates with child scopes intersecting $U_0$ in $I,J$. Track a set of $x_v M$ distinct true positives, each with a trace visiting one of these gates. Suppose the number of distinct false positives having some trace through any of the gates is at most $f_v M$. Then
\[
                        q_v\ \ge\ h_v w_{f_v}(x_v).
\]
\end{lemma}
\begin{proof}
A gate gives one box on its two child scopes and the exterior. The first two factors are the models of the children. The third is the union of the accepting contexts, viewed as assignments to all exterior variables. Either child proof can be substituted in any such context by decomposability. Thus every point of the box has an accepting trace through that gate, even when there are many paths to it.

We adapt the two-block sampling in~\cite[Section~4.2]{DE} to a three-block grid. Fix the variables outside $U_0$ uniformly at random. In each of $I,J,R$, independently keep one uniformly random assignment for each attainable local syndrome. The empty block has one assignment. On this grid each box is still a box, and any two syndrome labels determine at most one completing label for a true word. Every full word, true or false, survives with probability
\[
 2^{-(n-|U_0|)}(K_IK_JK_R)^{-1}=h_v/M.
\]
Write $t$ for the number of surviving tracked words and $z$ for the number of surviving distinct false words in the union of the boxes. Hence $\E t=h_v x_v$ and $\E z\le h_v f_v$.

Assign each tracked survivor $i$ to a witnessing box with child side lengths $a_i,b_i$. At most $a_i b_i$ tracked words can be assigned to that box. Changing just one of these labels gives $d_i=a_i+b_i-2$ distinct false neighbours in it. A false point receives at most one charge per child direction, even from different boxes, so $\sum_i d_i\le2z$. For $t>0$, the arithmetic--geometric mean inequality and convexity give
\[
 q_v\ge\sum_i\frac1{a_i b_i}\ge
 \sum_i(1+d_i/2)^{-2}\ge\frac{t^3}{(t+z)^2}.
\]
The right side is taken as zero when $t=0$. H\"older's inequality gives
$(\E t)^3\le q_v(\E(t+z))^2$. Substitution proves the claim, including the trivial case $x_v=0$.
\end{proof}

\subsection{Choosing a proof for each true positive}

Fix any one accepting trace for every true positive. Retain the traces testing every variable in $U_0$, and project each to $U_0$ by removing other leaves and suppressing unary vertices, OR choices and empty branches. Write $x_T M$ for the number of retained words giving the labelled tree $T$. Write $K$ for the number of different such trees, $p_0=\sum_T x_T$, $F=|A\setminus C|$ and $f=F/M$. Flipping a missing representative gives an accepted false word. Its syndrome identifies the flipped column and hence the representative, so distinct pairs of word and missed representative have distinct images. Consequently
\begin{equation}\label{eq:mass}
                 p_0\ge (L-F)/M\ge 1-\eps
\end{equation}
under strong error at most $\eps<1$. On a tree of representatives let $P_0(T)$ be the sum of its split costs $h_v$.

\begin{theorem}[Selected trees]\label{thm:trees}
For every such choice of traces, with $s_\land$ binary AND gates,
\begin{equation}\label{eq:tree-weight}
          \sum_T w_f(x_T)P_0(T)\le s_\land .
\end{equation}
In particular under strong error at most $\eps<1$,
\begin{equation}\label{eq:tree-bound}
 D(C)\le O\left(1+n_+ +s_\land\frac{(p_0+Kf)^2}{p_0^3}\right).
\end{equation}
\end{theorem}
\begin{proof}
If a retained trace visits a gate, every representative in the gate's scope is tested there. A test outside it would violate decomposability at the first branching of the two paths. Thus a surviving product yields the same projected split on all retained uses. For split $v$ let $q_v$ count its distinct witnessing gates. We have $\sum_v q_v\le s_\land$. Apply Lemma~\ref{lem:local-grid} to all retained words using the split, with $x_v=\sum_{T\ni v}x_T$ and $f_v=f$. Since $w_f(x)/x$ is nondecreasing for $x>0$, $w_f$ is superadditive. Summing over splits proves~\eqref{eq:tree-weight}.

H\"older gives $\sum_T w_f(x_T)\ge p_0^3/(p_0+Kf)^2$. Choose a tree of at most the resulting weighted average cost. Replace each representative leaf by a tree on its identical columns. The ranks at the old splits are unchanged and each new split costs at most four. Lemma~\ref{lem:synth} gives~\eqref{eq:tree-bound}. For at most one representative the expansion alone suffices.
\end{proof}

This bound can be realized without enumerating the $K$ trees. In the trace algorithm intersect scopes with $U_0$, require all its variables at the output, and disallow OR choices dropping a representative of the parent. Minimize $P_0$ over the remaining satisfiable traces, recomputing satisfiability after excluding choices. Every retained trace is available. The optimum tree is then expanded as above.

Put $\overline B=F_*/F$ for $F>0$ and zero otherwise. For any fixed cap $\eps_0<1$, combining~\eqref{eq:tree-bound} with the false-trace term of Theorem~\ref{thm:overlap} yields
\begin{equation}\label{eq:two-limits}
 \boxed{\quad D(C)=O_{\eps_0}\!\left(S[1+f\min\{K,\overline B\}]^2\right).\quad}
\end{equation}
The same bound holds for exact structured deterministic output. The restrictions concern different words. The tree count uses one chosen proof per correctly accepted word. The mean $\overline B$ counts all accepting proofs of each incorrectly accepted word. No sufficiency claim for obtaining a saving follows from having many of both.

\subsection{A stronger conclusion for codes with few disjoint subcodes}\label{sec:sink}

Suppose $C$ is linear of distance at least three. Its check matrix has neither a zero column nor a repeated column, so $U_0=[n]$. Let $d(X)$ denote the dimension of the subcode supported entirely in $X$. Assume that
\begin{equation}\label{eq:disjoint}
  X\cap Y=\varnothing\ \Longrightarrow\ \min\{d(X),d(Y)\}\le u,
       \qquad \dim C-1>u .
\end{equation}
A tree on all coordinates has a canonical split once a distinguished coordinate is fixed. Direct each edge towards the side with supported dimension greater than $u$, if present. In a tie, direct it towards the distinguished coordinate. At any vertex the outgoing sides are disjoint. Two large sides violate~\eqref{eq:disjoint}, two tie sides cannot both contain the distinguished coordinate, and the complement of a tie side cannot contain a large side. Thus the outdegree is at most one. A finite tree has exactly one such sink, by counting edges. No leaf can be a sink since its complement supports dimension at least $\dim C-1$. Both root edges induce the same bipartition and select the same side. Thus one enters the root and the other leaves it. The sink is a nonroot internal vertex, and each of its three incident parts has supported dimension at most $u$. Hence
\[
                 h_v=M2^{-d(I)-d(J)-d(R)}\ge H_0:=M2^{-3u}.
\]
Whether a split is this sink is determined solely by its incident coordinate sets with the exterior distinguished.

\begin{theorem}[Distinct coordinate splits]\label{thm:sink}
Under~\eqref{eq:disjoint} and the distance assumption, let $J_*$ count the distinct sink splits of the retained true traces, for any choice of one trace per true positive. If $\eps<1$, then
\begin{equation}\label{eq:sink}
 s_\land\ \ge\
 \frac{H_0\,p_0^3}{\bigl(p_0+f\min\{J_*,\overline B\}\bigr)^2}.
\end{equation}
\end{theorem}
\begin{proof}
Group retained words by their sink split. For each selected split $v$ take the distinct gates witnessing it and let $f_v M$ count the false words with any accepting trace through one of these gates. We have $\sum_v f_v\le J_* f$. Also
\[
                          M\sum_v f_v\le F_* .
\]
Indeed, complete any partial false trace by the gap construction of Section~\ref{sec:extract}. Complete the OR gaps before suppressing empty branches, even if a chosen branch ends at a true constant. After completion the leaves below each child are precisely its syntactic scope, by induction on the trace. Both scopes of a counted product are nonempty, so its split survives. Any counted product has to be the unique sink in this completed tree. Therefore a false trace can witness at most one of the selected splits. A false word counted at several splits must have at least as many traces.

Write $x_v M$ for the retained group sizes. Now $\sum_v x_v=p_0$. Lemma~\ref{lem:local-grid} and H\"older yield
\[
 s_\land\ge\sum_v q_v\ge H_0\sum_v\frac{x_v^3}{(x_v+f_v)^2}
       \ge H_0\frac{p_0^3}{(p_0+\sum_v f_v)^2} .
\]
The two bounds on the sum give~\eqref{eq:sink}.
\end{proof}

\section{Sparse codes with a polynomial saving}\label{sec:gap}

We prove Theorem~\ref{t:main}. Three blocks carry local labels subject to a sum constraint. We temporarily relax that constraint. Different choices of slots allow each product to vary its three labels independently, while many products share their incorrect assignments. Restricting the selector to a subspace reduces the number of products. Detector bits rule out two large subcodes on disjoint supports. A sparse extension preserves both the exact lower bound and locality of the products. The use of sparse auxiliary codes is motivated by~\cite{SSexp}.

We use local notation throughout the construction. Write $\ell=\rk P$ for the selector rank, $\nu$ for the number of extra bits in the fourth group, $\pi_{\rm s}$ for the sampling probability, and $\omega$ for the fraction of good selectors among all binary strings. Here $D$ is a subspace, $D(C)$ is a circuit size, $L$ is a matrix and $B$ denotes the fourth group. The notation of Section~\ref{sec:diversity} resumes in the corollary on competing circuits.

\subsection{Sparse random linear maps}

All spaces are over $\F$. Set
\[
 \begin{gathered}
 \alpha=0.33066,\quad \beta=0.244316,\quad \gamma=0.056677,\\
 \rho=10^{-9},\quad\eta=10^{-5},\quad c=10^{20}.
 \end{gathered}
\]
Take $r$ sufficiently large and divisible by $10^7$. Write
\[
 k=\gamma r,\qquad \xi=\lceil\rho r\rceil,\qquad
 t=k-\xi,\qquad m=\alpha r .
\]
Write $H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)$. We use
\begin{equation}\label{e:entropy}
 a_*=\alpha(1-H_2(\beta/\alpha))>0.05672765,\qquad
 b_*=H_2(\alpha)-H_2(\beta)>0.11345500 .
\end{equation}
For reproducibility, write $x=2^j z$ with $j$ integral and $1\le z\le 2$, and set $u=(z-1)/(z+1)$. Integrating the geometric series from $0$ to $u$ gives
\[
 0\le \ln z-2\sum_{i=0}^{31}\frac{u^{2i+1}}{2i+1}
 \le \frac{2u^{65}}{65(1-u^2)} .
\]
Bounding both logarithms in $\log_2 x=j+\ln z/\ln 2$ this way gives
$0.056727658<a_*<0.056727659$ and $0.113455004<b_*<0.113455005$ by rational arithmetic.
We need $a_*>\gamma+2\rho$ and $b_*>2\gamma$. For the default parameters these margins exceed $5.06\cdot10^{-5}$ and $1.01\cdot10^{-4}$, respectively. All arguments below also apply to $\gamma=0.056727$, with smaller margins. We use $\beta/\alpha>1/2$ for the upper tail on $m$ bits in the selector lemma and $\beta<1/2$ for the lower tail on $r$ bits in the error estimate.

\begin{lemma}[Systematic extensions]\label{l:helper}
For each $\lambda\in\{k,2r,r+k\}$ one can sample a linear injection
$E_{\lambda}:\F^{\lambda}\to\F^{4\lambda}$ whose image is specified by checks with $O(\lambda)$ nonzero entries in total. The input coordinates are part of the output. With probability $1-o(1)$ every nonzero output has weight at least $4\eta\lambda$.
\end{lemma}
\begin{proof}
Put $n=4\lambda$. For each of $n$ coordinates draw three independent uniform neighbours among $n/2$ checks, reducing multiplicities modulo two. The nullity is at least $n/2$. In a nonzero solution supported on $j$ coordinates all check incidences from this support have even multiplicity. Hence $j$ is even and at most $3j/2$ checks are touched. For even $2\le j\le\eta n$ the probability of such a support is at most
\[
 \binom nj\binom{n/2}{3j/2}(3j/n)^{3j}
 \le \bigl(e^{5/2}3^{3/2}\sqrt{j/n}\bigr)^j .
\]
Put $c_1=e^{5/2}3^{3/2}$. For $2\le j\le\sqrt n$ the sum is bounded by the geometric series starting at power two with ratio $c_1 n^{-1/4}$. For $j>\sqrt n$ use the tail of the geometric series with ratio $c_1\sqrt\eta<1$. Both bounds tend to zero. Find an information set of the kernel by elimination, keep $\lambda$ of its coordinates as inputs and set the other information coordinates to zero with unary checks. The remaining coordinates are uniquely determined. No dense generator is needed in the check description.
\end{proof}

Take $r\ge4c$ in addition to the asymptotic requirements. Choose $\pi_{\rm s}$ as the smallest power of two at least $c/r$, so $c/r\le \pi_{\rm s}\le2c/r\le1/2$. In what follows a sparse matrix has independent Bernoulli-$\pi_{\rm s}$ entries, independent of all other matrices and of the auxiliary systems unless a dependence is specified. We use two basic facts.

\begin{lemma}[Rank and parity]\label{l:sparse}
Let $Z$ be a sparse $u$-by-$v$ matrix and $P$ a fixed $v$-by-$w$ matrix of full column rank. For $h\ge1$,
\[
 \Prb\bigl[\rk(ZP)\le \min(u,w)-h\bigr]
 \le 2^{\min(u,w)}\exp(-\pi_{\rm s}h^2).
\]
For a row $z$ of $Z$ and a fixed vector $x$, the bias of the parity $zx$ is
$\E(-1)^{zx}=(1-2\pi_{\rm s})^{\wt(x)}$.
\end{lemma}
\begin{proof}
The preimage of a codimension-$d$ subspace under $z\mapsto zP$ has codimension $d$. Revealing the nonpivot coordinates of $z$ fixes the required values of $d$ independent pivot bits. The probability of membership is at most $(1-\pi_{\rm s})^d$. Scan the first $\min(u,w)$ rows. If the asserted deficiency occurs there are at least $h$ dependent steps and the span before each such step has codimension at least $h$. At each of $h$ fixed step indices require both prior codimension at least $h$ and dependence of that row. The conditional bounds multiply to at most $(1-\pi_{\rm s})^{h^2}$. Sum over index sets. The bias identity follows from independence.
\end{proof}

Take a sparse $r$-by-$r$ matrix $G$ and let $W=R E_k$ for a sparse $r$-by-$4k$ matrix $R$, writing $E_k$ also for its matrix on column vectors. Independently sample a sparse $k$-by-$r$ matrix $P$ and put $\ell=\rk P$. For $a=(x,y)\in\F^{2r}$ let $\pi a=x$. Define
\[
 L=[G\mid I_r],\qquad K=\ker L,\quad K_0=K\cap\ker(P\pi),\quad D=L^{-1}(\im W).
\]
There are two slots at each of $r$ positions, one in each half of a vector of length $2r$. Write $\bar i$ for the mate of slot $i$. For a subspace $U$ write $U[T]$ for the subspace supported inside $T$, and $x_+=\max(x,0)$.

With probability $1-o(1)$ we have $W$ injective, $\dim D=r+k$, $k-\xi\le\ell\le k$ and, for all slot sets $T$,
\begin{equation}\label{e:rank}
 \begin{aligned}
 \dim K[T]&\le(|T|-r)_++\xi, &\dim D[T]&\le(|T|-r+k)_++\xi,\\
 \dim K_0[T]&\le(|T|-r-k)_++\xi .
 \end{aligned}
\end{equation}
Indeed, condition on successful auxiliary maps. For each helper input length $\lambda$ and $x\ne0$, $\wt(E_{\lambda} x)\ge4\eta\gamma r$ in each of the three dimensions. Thus every parity of a sparse row on such a vector has bias at most
\[
 b=\exp(-8c\eta\gamma),\qquad \log_2(1+b)<10^{-9}.
\]
The failure probability for injectivity is at most $2^k((1+b)/2)^r$. Apply the rank estimate to $P$. For $L_T$, $[L_T\mid W]$ and $\left[\begin{smallmatrix}G&I_r\\P&0\end{smallmatrix}\right]_T$, quotient out the chosen identity columns by deleting their rows. In the last case the rows contributed by $P$ all remain. The remaining matrix is of the form in Lemma~\ref{l:sparse}, with fixed map an identity or the block diagonal of an identity and $E_k$. The failure probabilities sum to $o(1)$ over $2^{2r}$ restrictions, since $\pi_{\rm s}\xi^2\ge100r$. The kernel for the second matrix before quotienting projects bijectively to $D[T]$ by injectivity of $W$. This proves~\eqref{e:rank}. In Construction II we also take a sparse $6r$-by-$(r+k)$ matrix $\Lambda$ in three vertical blocks $\Lambda_g$. By the same estimate, every subset of its rows has rank at least the minimum of its dimensions minus $\xi$, with probability $1-o(1)$.

\subsection{Selectors with a rank defect}

The sparse matrices need not have nonsingular principal submatrices. For $J\subseteq[r]$ of size $m$, the transversal $I$ uses first slots in $J$ and second slots elsewhere. Write $G_J=G_{J,J}$. Eliminating the identity columns outside $J$ shows that the rank of $L_I$ is $r-m+\rk G_J$. Thus $d=m-\rk G_J\le\xi$ by~\eqref{e:rank}.

Choose, from $G_J$ alone, a nonsingular minor with $m-d$ rows and columns. Define $P_J:\F^m\to\F^m$ by solving on those rows and columns with all other output coordinates set to zero. Then $G_JP_Jy=y$ for $y\in\im G_J$. The map has rank $m-d$ even on its full domain. Call $J$ good if $d\le\xi$ and
\begin{equation}\label{e:good}
 \wt(\one+P_J W_J s)\le\beta r
 \quad\text{for every }0\ne s\in\F^k ,
\end{equation}
where $W_J$ restricts rows.

\begin{lemma}\label{l:good}
With probability $1-o(1)$ at least half the $m$-subsets are good. On the simultaneous event of injectivity and the rank bounds, for each such $J$ there is a $t$-dimensional label space $V_J\subseteq\F^k$ and a linear lift $U_J:V_J\to D[I]$ satisfying $LU_Js=Ws$. Its first half is $P_JW_Js$ on $J$ and zero elsewhere.
\end{lemma}
\begin{proof}
Condition on the helper maps and on $G$ satisfying the $K$ bound in~\eqref{e:rank}. Do not condition on any event involving $R$. For fixed $s\ne0$ the independent entries of $W_Js$ give every vector probability at most $2^{-m}(1+b)^m$. Each output of $P_J$ has at most $2^\xi$ preimages. Counting vectors of weight greater than $\beta r$ by the binary tail bound, the probability of failure for a fixed $J$ is at most
\[
  2^{k+\xi}(1+b)^m 2^{-a_* r}=2^{-\Omega(r)}
\]
by~\eqref{e:entropy}. Markov's inequality for the fraction of failures proves the first assertion. This argument needs no independence across selectors.

The space of $s$ for which $W_Js\in\im G_J$ has codimension at most $d$. Choose any $t=k-\xi$ dimensional subspace $V_J$ in it. Set the first slots as stated, the second slots on $J$ to zero and those off $J$ to the values required by $LU_Js=Ws$. This is a linear lift, injective since $W$ is. Write $H_J=U_J(V_J)$, so $\dim(D/H_J)=r+\xi$.
\end{proof}

\subsection{Messages and the exact lower bound}

A message consists of $a_1,a_2,a_3\in D$, each with a unique label $w_g\in\F^k$ defined by $La_g=Ww_g$. Its slack is $s=w_1+w_2+w_3$. In Construction II also include an arbitrary $B\in\F^{r+k}$. Put $\nu=0$ in I and $\nu=r+k$ in II. Before any selector restriction each slack slice contains
\[
                        M_0=2^{3r+2k+\nu}
\]
messages. Two labels can be chosen freely, and for fixed labels the first halves of all three groups are arbitrary and determine the second halves. In the identity
\[
       a_1+a_2+a_3=(v,Gv+Ws)
\]
the selector $v=\sum_g\pi a_g$ is therefore uniform in each slice. The new target is defined by the joint requirement
\begin{equation}\label{e:target}
                   s=0,\qquad Pv=0 .
\end{equation}
It contains exactly $M=M_0\,2^{-\ell}$ messages. In particular a codeword using only one original group and no $B$ has its nonzero raw group in $K_0$.

\paragraph{Core coordinates.}
Include the raw bits of every group, including $B$ when present. For each group $x$ of dimension $\lambda$ in raw bits, include $12r$ detector bits of the form $zE_{\lambda} x$, with independent sparse rows $z$. With probability $1-o(1)$ any two nonzero inputs of the same group, including equal ones, have a detector bit equal to one on both. Equivalently, each detector map is injective and its image is an intersecting linear code~\cite{CL}, \cite[Definition~1.3]{BSS}. A general probabilistic existence bound is given in~\cite[Theorem~3.12]{BSS}. We verify the property here for the specified sparse sampling after $E_{\lambda}$. Indeed, the probability for a single row is at least $(1-2b)/4$ by expanding the two parity indicators and using the nonnegative bias for the sum. There are at most $2^{4r}$ ordered pairs per group, and $2^{4r}(3/4+b/2)^{12r}=o(1)$.

Also include the bits
\[
 a_{g,i}+a_{h,\bar i}\qquad(g<h,\ i\in[2r]).
\]
In II add $a_{g,i}+(\Lambda_g B)_i$ for all $g,i$. Let $C^{\rm core}$ be the core encoding of the messages satisfying~\eqref{e:target}. Subsection~\ref{s:checks} will keep these coordinates and extend them to a code $C$ with sparse checks.

\paragraph{Why a large split forces many gates.}
For a linear code $C_0$ let $d(X)=\dim C_0[X]$. Suppose no two codewords differ on one bit only. Every accepting trace of an exact DNNF must test every variable since otherwise that bit could be flipped. After binarizing ANDs and suppressing constant-only subtrees and unary nodes, each accepting trace yields a binary tree on the coordinates. Each used gate's trace tests its whole syntactic scope. A variable omitted within that gate cannot be tested by any exterior AND sibling, by decomposability. Flipping it would then preserve the whole trace, even if the variable occurs only in a discarded OR alternative.

Suppose every such tree contains an internal node whose incident components have coordinate sets $I,J,R$ with $d(I)+d(J)+d(R)\le h$, allowing empty $R$ at the root. The node corresponds to a binary AND. All words with a trace using that gate lie in one Cartesian product on $I,J,R$ contained in $C_0$. Indeed either child assignment can be freely replaced by another model of that child in any accepting context of the gate. The three scopes are fixed by the gate. Holding two factors fixed shows that differences in the third belong to the supported subcode of that block. Each gate thus covers at most $2^h$ codewords if it has this split. Covering all codewords gives
\begin{equation}\label{e:gate}
       \dd(C_0)\ \ge\ \Omega\bigl(|C_0|\,2^{-h}\bigr).
\end{equation}
Binarization costs only a constant factor with wires counted. The detector property together with the raw coordinates excludes weight-one core words.

\paragraph{Disjoint subspaces.}
A subspace uses a group if its projection on the group is nonzero. Disjointly supported subspaces cannot use a common group, by the detectors. Let $T_g(U)$ consist of slots occupied by some word of a subspace $U$ in group $g$. If $U$ occupies slot $i$ in $g$, a disjointly supported $V$ cannot occupy $\bar i$ in another original group $h$. Otherwise they both use the same cross-group coordinate, as each is zero in the other's group. In II write $b(U)$ for the dimension of its projection on $B$. Every row of $\Lambda_g$ indexed by $T_g(U)$ annihilates the projection of $V$ on $B$. When $V$ uses $B$, this follows from $U$ being zero there and from the extra cross-group bits.

\begin{lemma}[Disjoint supports]\label{l:sink}
In either core code, if two subcodes have disjoint supports, at least one of them has dimension at most $3\xi$. Consequently
\[
                   \log_2\dd(C^{\rm core})\ge \log_2 M-9\xi-O(1).
\]
\end{lemma}
\begin{proof}
Suppose that $U,V$ have disjoint supports and both dimensions exceed $3\xi$. They cannot both use $B$, so write $U$ for one that does not. In I the references to $B$ are vacuous.

First suppose that at most one $T_g(U)$ has size greater than $r-k$. By~\eqref{e:rank}, setting the two smaller projections to zero loses at most $2\xi$ dimensions. What remains is supported in one original group, lies in $K_0$, and has dimension greater than $\xi$. It therefore occupies more than $r+k$ slots. The other subcode $V$ avoids that group and the mates of these slots in both other groups. Each remaining original projection of $V$ has dimension at most $\xi$ by the bound on $D[T]$. The projection onto $B$ also has dimension at most $\xi$ because more than $r+k$ rows of $\Lambda$ annihilate it. This contradicts $\dim V>3\xi$.

Otherwise at least two original slot sets of $U$ have size greater than $r-k$. Hence $V$ uses at most one original group, with fewer than $r+k$ available slots. Its projection there lies in $K_0$ by~\eqref{e:target}, even when $B$ is present, and has dimension at most $\xi$. At least $2(r-k)>r+k$ rows of $\Lambda$ annihilate the projection onto $B$ in II. Thus $\dim V\le2\xi$.

For the gate bound orient each edge of a trace tree toward a side supporting dimension greater than $3\xi$ if there is one, arbitrarily otherwise. The first claim makes this well defined. A leaf cannot be a sink since its complement supports dimension at least $\log_2 M-1$. At an internal sink the three incident components support total dimension at most $9\xi$. Apply~\eqref{e:gate}.
\end{proof}

\subsection{Linear length with at most three occurrences}\label{s:checks}

We specify the final code by a homogeneous binary system. Include the label bits $w_g$. Impose $La_g=R E_k w_g$ separately in each group and compute the $k$ bits of $P\pi a_g$ within each group. The two sets of terminal checks are the coordinatewise ternary XORs for $w_1+w_2+w_3=0$ and $\sum_g P\pi a_g=0$. Insert the helper systems for $E_k w_g$, $E_{2r} a_g$ and, in II, $E_{r+k}B$, identifying input positions with the corresponding bits. Impose the detector equations using their sparse rows on the helper bits. Impose the original cross-group bits directly by ternary equations. In II first compute all $y_{g,i}=(\Lambda_g B)_i$ within the $B$ group. The final equations for the extra bits are ternary in $a_{g,i},y_{g,i}$ and the output bit.

\paragraph{A bound on the number of occurrences.}
Count coordinates and check incidences \emph{before} shortening rows and copying columns. Denote the two counts by $n_0,W_0$. All bounds below include the terminal checks. We give deliberately loose constants so that unary pins, auxiliary bits and repeated uses of a matrix are included.

The sum of the input lengths of the systematic helper instances is at most $3(k+2r)+(r+k)\le 11r$. A helper with input length $j$ contributes $4j$ coordinates, at most $12j$ check incidences and at most $3j$ unary pins. Besides the helpers there are at most $3r$ selector-check outputs, $48r$ detectors, $6r$ intermediate fourth-block outputs and $12r$ cross-group outputs. Hence $n_0\le113r$.

Let $X_{\rm wt}$ count ones in the distinct random matrices, counting each shared entry only once. The numbers of Bernoulli entries in $G,R,P,\Lambda$ and the detector matrices sum to at most
\[
  (1+4+1+12+4\cdot12\cdot8)r^2=402r^2 .
\]
Thus $\E X_{\rm wt}\le804cr$. By independence and $1+z\le\exp z$,
\[
 \Prb[X_{\rm wt}>2000cr]\le
 \exp\bigl(((e-1)804-2000)cr\bigr)\le\exp(-600cr).
\]
No sampled entry is used more than three times. The terms in the following count cover, in order, the helpers, the identity in the label equations, the selector outputs, the detector outputs, the fourth-block intermediate outputs, both families of cross-group rows and both sets of terminal rows.
\[
 W_0\le3X_{\rm wt}+(165+3+3+48+6+36+6)r=3X_{\rm wt}+267r .
\]

\paragraph{Reducing all row and column weights.}
Cancel repeated terms modulo two and drop empty checks. Leave rows of weights one, two and three unchanged. In a row $z_1+\cdots+z_d=0$ of weight $d\ge4$, introduce $d-3$ fresh coordinates for the prefix sums $s_i=z_1+\cdots+z_i$ for $2\le i\le d-2$. Use the defining ternary rows $s_2=z_1+z_2$, $s_i=s_{i-1}+z_i$ for $i\ge3$ and the final check $s_{d-2}+z_{d-1}+z_d=0$, as in~\cite[Section 4.1]{M}. These $d-2$ rows have a unique lift for each word satisfying the original check. With $J_{\rm occ}$ the total incidence count after this step, $J_{\rm occ}\le3W_0$.

For \emph{every} coordinate of resulting degree $j\ge1$, including every helper, pinned bit and partial sum, use $j$ copies, retaining the original as the first. Match occurrences bijectively to copies and impose equalities along the path of copies. For completeness the counting rule retains an isolated coordinate once. The bounds allow this case even when all coordinates occur. This gives the following column counts.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Position & Ordinary rows & Equality rows & Total weight\\
\midrule
Isolated coordinate & 0 & 0 & 0\\
Single occurrence & 1 & 0 & 1\\
Path endpoint, $j\ge2$ & 1 & 1 & 2\\
Internal copy, $j\ge3$ & 1 & 2 & 3\\
\bottomrule
\end{tabular}
\end{center}
All equality rows have weight two. Each fresh prefix sum occurs twice, so only original coordinates can be isolated. Consequently on the stated weight event
\[
  r\le N=J_{\rm occ}+\#\{\text{isolated coordinates}\}
        \le 3W_0+n_0\le 20000cr.
\]
Every copy is forced by its source. We construct all paths before relaxing either family of terminal checks. No long row mixes different groups, so no fresh prefix sum creates a dependency across groups.

Omit only the two sets of terminal checks, retaining the equality links. Every message in every slack slice has a unique extension to this system. In particular $W$ injective makes the labels unique given the raw groups. All added coordinates depend linearly on the message. Every extended group, including $B$ when present, contains its own systematic helper word. Hence
\[
  \dim C=3r+2k+\nu-\ell,\qquad d_{\min}(C)\ge 4\eta r.
\]
Indeed every nonzero message changes a raw group of length at least $r$, and its helper word persists as distinct coordinates. This proves positive rate and relative distance in the final length. For example the preceding bounds give $\dim(C)/N\ge3/(20000c)$ and $d_{\min}(C)/N\ge4\eta/(20000c)$. These are asymptotic guarantees with very small constants.

Forgetting the added coordinates of $C$ gives precisely $C^{\rm core}$. In an exact DNNF one may replace each literal of a forgotten variable by true. Existential projection distributes over OR and over ANDs on disjoint variables. Thus Lemma~\ref{l:sink} also lower-bounds $\dd(C)$.

\paragraph{Locality for the approximant.}
Keep each local extension with its raw group or with $B$. The outputs $a_{g,i}+a_{h,\bar i}$ and, in II, $a_{g,i}+y_{g,i}$ require a separate placement rule depending on the transversal $I$, given in Subsection~\ref{sec:placement}. Each copy stays with its source. No partial sum mixes groups, since the final cross-group and terminal equations already have arity three. Only terminal equations are relaxed when defining the full encoding. We use these facts below to count complete assignments rather than witnesses projected onto a smaller space.

\subsection{Overlapping products with small error}

We construct the initial layers in the \emph{full} zero-slack slice, temporarily ignoring $Pv=0$. For a good selector $J$ take $v=\one_J$ and $y=(v,Gv)$. Consider all zero-slack messages with this selector. Fix $B$ in II. Partition the messages by their three cosets $a_g+H_J$ in $D/H_J$. A triple of cosets is feasible precisely when their sum equals $y+H_J$, since one representative can be adjusted to make the sum exactly $y$. Thus there are
\[
                      2^{2(r+\xi)+\nu}
\]
feasible choices, including the choice of $B$. In each such choice let the three groups vary independently over their full cosets. Call the set of extended encodings a box. To see the effect on a fixed zero-slack representative, the changes are $a_g\mapsto a_g+U_J u_g$ with $u_g\in V_J$. The slack becomes $s=u_1+u_2+u_3$ and the group sum becomes $y+U_Js$. Each box contains $2^{3t}$ words, exactly $2^{2t}$ with zero slack. The latter all have the same selector. For $s\ne0$ the first half of the sum has weight at most $\beta r$ by~\eqref{e:good}. This counts the effect of all three changes using the same lift.

Let $A_0$ be the union over all good selectors and $C_{\rm full}$ the full zero-slack slice. Uniformity of the first half in each of the $2^k-1$ nonzero slices, and uniqueness of extension, give
\[
 \frac{|A_0\setminus C_{\rm full}|}{M_0}\le (2^k-1)2^{-r(1-H_2(\beta))}.
\]
The fraction of the full selector space covered is
$\omega\ge \binom r m/(2\cdot 2^r)\ge 2^{-r(1-H_2(\alpha))-O(\log r)}$.
Translations by words of $C_{\rm full}$ realize every selector shift $z$ by adding $(z,Gz)$ to $a_1$, with the associated changes in every extended coordinate. These translations are allowed to leave the restricted target. By averaging, a shift covers at least a $\omega$ fraction of the remaining selectors in $\ker P$. At most $\lceil(r\ln 2+1)/\omega\rceil$ shifts suffice to cover that kernel.

For each $v\in\ker P$ keep exactly one translated layer, consisting of the translated boxes for the corresponding original selector. Discard \emph{all} other layers. In every retained box, every word of zero slack has the same selector $v$ and hence passes $Pv=0$. Thus the union $A$ introduces no false positives of zero slack. The nonzero-slack words are bounded by the previous estimate summed over shifts. Using $M=M_0\,2^{-\ell}$ gives
\begin{equation}\label{e:err}
 C\subseteq A,\qquad
 |A\setminus C|/M\le 2^{k+\ell-b_*r+O(\log r)}
 \le 2^{(2\gamma-b_*)r+O(\log r)}=2^{-\Omega(N)} .
\end{equation}
Inside each layer the boxes are disjoint by their raw bits. Each true word specifies its selector and occurs in exactly one retained box. Within a translated layer the two terminal syndromes change together as
$(s,P\pi U_Js)$ for $s\in V_J$. This explains why the added restriction does not split a true part of a box.

\subsection{Circuits and the two size comparisons}\label{sec:placement}

For a given selector let each group keep its own raw bits, detectors and local extensions. Each original cross-group bit uses one slot in $I$ and the other outside $I$. Put the bit with the group of the endpoint in $I$. In II put the extra bit $a_{g,i}+y_{g,i}$ in group $g$ for $i\in I$, and in the fourth block otherwise. All $B$ bits and $y_{g,i}$ belong to that fourth block. For each box that block is fixed, since every group has fixed exterior $e_g=a_g|_{I^c}$. All copies follow the source bit. Each remaining block depends only on the choice within its own coset. The box is therefore a Cartesian product. Translations are implemented by flipping literal signs throughout a copy of the translated layer.

\paragraph{I. Sharing a table across cosets.}
Fix $J$ and a group $g$. Order the other two groups as $h,l$. Choose distinct slots $i_1,\ldots,i_t\in I$ giving an information set on $H_J$. In a fixed coset of $H_J$ the bits at these slots are free and uniquely specify the whole group. At level $j$ remove from the output block the two cross-group bits incident with each of $i_1,\ldots,i_j$ in group $g$, together with their copies. Key the remaining local gate by
\[
 \underbrace{a_g+H_J}_{r+\xi\ {\rm bits}},\quad
 \underbrace{a_{g,i_1},\ldots,a_{g,i_j}}_{j\ {\rm bits}},\quad
 \underbrace{e_h\ \text{outside }\{\bar i_1,\ldots,\bar i_j\}}_{r-j\ {\rm bits}} .
\]
This is sufficient. The own coset fixes $e_g$ and $e_1+e_2+e_3=y|_{I^c}$ fixes the needed part of $e_l$. The removed exterior bits affect no retained coordinate of this block. In particular the other groups' full cosets are unnecessary here, even when exteriors no longer identify cosets.

At level $t$ a conjunction specifies all remaining coordinates. At each previous level branch on the next pivot bit, use the child with the longer prefix and shorter exterior, and conjoin the removed bits of this step with their required values. These restored coordinates are disjoint from the child scope. The two branches disagree on the raw pivot bit, still tested by the child. Thus every local gate is deterministic. The number of keys per level is at most $2^{2r+\xi}$. With a product of the three local gates for each box and one outer OR, the size for all $2^{r-\ell}$ retained layers is
\[
                    S_{\rm I}\le 2^{3r-\ell+2\xi+O(\log r)}\le 2^{3r-k+3\xi+O(\log r)} .
\]

\paragraph{II. Sharing entire lists.}
Use one OR of $2^t$ conjunctions per local list in each original block. The patterns differ on raw bits. For each fixed triple of cosets a list in block $g$ depends on $B$ only through the $r$ rows of $\Lambda_g$ indexed by $I$. The kernel has dimension at least $k$. Each list therefore serves at least $2^k$ choices of $B$, paying for all $2^t$ patterns since $t\le k$. The constant fourth block costs $O(N)$ per box. This sharing holds within each layer, including after its fixed translation. Take one outer OR over boxes, each a product of three lists and the fourth block. The size satisfies
\[
                    S_{\rm II}\le 2^{4r+k-\ell+2\xi+O(\log r)}\le 2^{4r+3\xi+O(\log r)} .
\]
Only the output OR may overlap and every true word has one trace. The same uniqueness holds in I. Both circuits have at least one separate top product per box and thus have size $2^{\Theta(N)}$.

\paragraph{Exponents.}
Using Lemma~\ref{l:sink} and projection, the lower limits of $\log\dd(C)/\log S$ are at least
\[
 \frac{3+\gamma-9\rho}{3-\gamma+3\rho}>1.038512,\qquad
 \frac{4+2\gamma-9\rho}{4+3\rho}>1.028338,
\]
respectively. The inequalities are strict, so rounding, polynomial factors and binarization do not affect the claimed powers for sufficiently large $r$. This calculation takes the two extremes of $\ell$ separately. For a common $\ell$ both numerator and denominator have the form $A-\ell$ and $B_0-\ell$, with $A>B_0$ for large $r$. The quotient is increasing in $\ell$, so using $\ell=k-\xi$ in both would replace $9\rho$ by $8\rho$ in both numerators. We use the weaker bounds throughout.

\paragraph{Sampling.}
The algorithm samples the helper checks, obtains information sets by elimination, samples the sparse matrices and presents the extended checks. It need not find good $J$, their lifts or the covering shifts. Those certify the existence of the small approximant. All required events hold simultaneously with probability $1-o(1)$ by the preceding bounds. For worst-case polynomial runtime use $O(\log r)$ random bits per dyadic Bernoulli trial and draw each uniform check neighbour by sampling a binary integer of the shortest sufficient bit length, rejecting out-of-range values. Each attempt succeeds with probability at least $1/2$. After $\lceil4\log_2 r\rceil$ failed attempts for any one neighbour, or if $X_{\rm wt}>2000cr$, return a fixed fallback. The $O(r)$ neighbour draws contribute $O(r^{-3})$ to the fallback probability by a union bound, and the weight test contributes at most $\exp(-600cr)$. All matrix work, including information-set selection, has polynomial worst-case cost. Padding by coordinates fixed to zero can make the output length a fixed multiple of $r$ if desired. Insert their negative literals into each top product, leaving the output OR in place. This completes the proof of Theorem~\ref{t:main}.

\subsection*{A bounded-occurrence CNF consequence}
Both codes in Theorem~\ref{t:main} are model sets of linear-size CNFs of width at most three on the very same $N$ coordinates, with each variable appearing in at most six clauses, at most three times in each polarity. To see this, take the checks after splitting long equations and making copies. Each copy belongs to at most one check apart from the links between copies. Express that check by forbidding each wrong local assignment with one clause. A ternary XOR needs four clauses, two of each polarity at each variable. Shorter checks need fewer. For every set of $j\ge2$ copies use a directed cycle of implications in place of the equality chain. The cycle enforces equality and adds one occurrence of each polarity per copy. The set of models is unchanged. The DNNF gap and the error bound therefore transfer without projection or new variables.

In particular $\dd(C)/S=2^{\Omega(N)}$ in both families, since $S=2^{\Theta(N)}$ and $\tau>1$. The upper bound on $\log_2 S$ in either construction is at most $(4+3\rho)r+O(\log r)$. For the default parameters, by~\eqref{e:entropy} and~\eqref{e:err}, the relative error is at most $S^{-1/41000}$ for sufficiently large $r$.

\subsection*{Choice of constants and limitations}
For the default parameters $b_*-2\gamma>0.000101>(4+3\rho)/41000$. Alternatively, $\gamma=0.056727$ gives the stronger powers $1.038546$ and $1.028363$ from the same rational comparisons, with $b_*-2\gamma>10^{-6}>(4+3\rho)/5000000$. In the alternative families the guaranteed relative error is $S^{-1/5000000}$ or smaller. All powers stated here are rounded down.

Our sampling rule assumes $r\ge4c=4\cdot10^{20}$ and $10^7\mid r$. The guarantees hold for all sufficiently large such $r$, with no explicit threshold for success. The guaranteed rate and relative distance are extremely small. Randomized sampling of parity checks does not efficiently certify the properties or produce the exponential-size approximant. No restriction to graph incidence matrices is claimed. The two rows of the theorem may use different codes.

\subsection{Consequences for all competing approximations}

\begin{corollary}\label{cor:competitor}
On the families in Theorem~\ref{t:main}, inequality~\eqref{eq:headline} holds for any choice of one accepting trace per correctly accepted word and any fixed distinguished coordinate. For $S\le S_0^{1+o(1)}$, the exponents $(\tau-1)/2$ before the vanishing loss are $0.019256$ in I and $0.014169$ in II with the default parameters. They are $0.019273$ and $0.0141815$ with the alternative choice.
\end{corollary}
\begin{proof}
Projection of the extended code to the core is linear and bijective. It preserves dimensions of subspaces and sends subspaces with disjoint supports to subspaces with disjoint supports. Thus Lemma~\ref{l:sink} implies~\eqref{eq:disjoint} on the full code with $u=3\xi$ for all sufficiently large $r$. Its distance is at least three. In the notation of Section~\ref{sec:sink} we have $H_0=M2^{-9\xi}$. The strict exponent calculations above bound this quantity itself below by $S_0^\tau$ for all sufficiently large $r$.

For the competitor, apply Theorem~\ref{thm:sink} and use $s_\land\le S$, $1\ge p_0\ge1-\eps_0>0$. This gives
\[
 f\min\{J_*,\overline B\}
 \ge (1-\eps_0)^{3/2}\sqrt{H_0/S}-1
 \ge (1-\eps_0)^{3/2}\sqrt{S_0^\tau/S}-1 .
\]
If $S\le S_0^{1+o(1)}$, the right side is at least $S_0^{(\tau-1)/2-o(1)}$. For unbounded products this applies to any fixed binary refinement with the usual constant-factor size change. The splits are those of that refinement.
\end{proof}

\paragraph{How many splits can one false positive use?}
Corollary~\ref{cor:competitor} forces both counts to be large. In our examples even the largest number $B_{\max}$ of accepting traces of a single false positive can be much smaller than the total number of selected sink splits. For either construction and either parameter choice, with probability $1-o(1)$ under the same sampling rule, we can choose the approximants so that for every distinguished coordinate
\[
   f\min\{J_*,\overline B\}=f\overline B=2^t-1,
   \qquad J_*\ge S_0^{1/20} B_{\max}.
\]

\begin{proof}
Use one lift $U_J$ across all shifts of each original selector $J$. In every box join blocks 1 and 2 first, leaving block 3, any fourth block and any padding on the other side of the top product. This preserves the size bounds and OR depth.

Any two original blocks together support a $t$-dimensional subcode. Put the same $U_Ju$, $u\in V_J$, in both raw groups and zero elsewhere in the message. The slack and selector vanish. Since the lift is supported on $I$, only the endpoint in $I$ can change a cross bit, which lies in that endpoint's block. In II, $B=0$, so a changed extra bit $a_{g,i}+y_{g,i}$ has $i\in I$ and lies in block $g$. Local extensions and copies stay with their sources. The lift is injective, proving the dimension claim.

At the product joining blocks 1 and 2, the side containing this vertex on each incident edge contains two original blocks. Since $t>3\xi$, all three edges point inwards. This sink split depends only on $J$. Conversely, raw bits identify the blocks and the bit $a_{1,i}+a_{2,\bar i}$ lies with block 1 exactly when $i\in I$, recovering $J$. Every box contains true words, so $J_*$ counts exactly the original selectors used. Each selector and shift $z$ determine one layer label $v=\one_J+z$. The covering bound on the shift set $Z$ gives
\[
   J_*\ge 2^{r-\ell}/|Z|\ge 2^{(H_2(\alpha)-\gamma)r-O(\log r)}.
\]

Fix a false positive with observed selector $v'$. Its slack $s$ is nonzero since every zero-slack word in a retained layer belongs to $C$. Each trace gives $x=\pi U_Js=v'+v$. These $x$ are distinct since each $v$ has one retained layer, the boxes in it are disjoint, and the local circuits are deterministic. Hence the traces also have distinct $J$, giving $\overline B\le B_{\max}\le J_*$.

Each box contributes $2^{2t}$ true and $2^{3t}-2^{2t}$ false incidences, so $F_*=(2^t-1)M$. Every false trace uses the sink product of its box, which also witnesses true words. Boxes with the same sink split have disjoint models. Thus $f_a=(2^t-1)x_a$ at every selected split $a$ in the proof of Theorem~\ref{thm:sink}. Both $M\sum_a f_a\le F_*$ and the H\"older step are equalities. As $p_0=1$, the lower bound in~\eqref{eq:sink} is $H_0 2^{-2t}$. The number of boxes is $M2^{-2t}$, each with a separate top product. The size estimates for I and II therefore give
\[
  2^{9\xi}\le \frac{s_\land}{H_0 2^{-2t}}\le 2^{9\xi+O(\log r)}.
\]

To bound $B_{\max}$, note that $U_Js=(x,Gx+Ws)$ is supported on a transversal. Hence $(Gx+Ws)|_{\operatorname{supp}x}=0$. Let $Q$ count all pairs $(s,x)\in(\F^k\setminus\{0\})\times\F^r$ satisfying this condition. The injection for each fixed word gives $B_{\max}\le Q$ simultaneously for all words. Fix successful helper maps and $G$ without conditioning on $R$. For fixed $s\ne0$, the coordinates of $Ws=RE_ks$ are independent, each taking any prescribed value with probability at most $(1+b)/2$ by the parity bound. Thus, conditionally,
\[
  \E Q\le(2^k-1)\sum_{x\in\F^r}((1+b)/2)^{\wt(x)}
       =(2^k-1)((3+b)/2)^r.
\]
By Markov's inequality, $Q\le r2^k((3+b)/2)^r$ except with probability at most $1/r$. Intersect this event with the earlier success events by a union bound. Using $\log_2(1+b)<\rho$ gives
\[
 \log_2(J_*/B_{\max})\ge
 [H_2(\alpha)-2\gamma-\log_2(3/2)-\rho]r-O(\log r).
\]
Concavity gives $H_2(\alpha)\ge3\alpha H_2(1/3)=\alpha(3\log_2 3-2)$. Since $3\alpha<1$ and $\log_2 3<2$, the coefficient in brackets exceeds $4\alpha-1-2\gamma-\rho>(4+3\rho)/20$ for both choices of $\gamma$. Now use $\log_2 S_0\le(4+3\rho)r+O(\log r)$.
\end{proof}

\section{Questions left open}

What is the smallest possible universal exponent for conversion at fixed positive strong error below one? The present bounds leave the interval $[1.038546,168/65]$. Both sizes in our separating examples are exponential in the code length. A second question is whether a cap on the number of distinct selected trees admits a sharp tradeoff analogous to the one for false-positive multiplicity. A third is whether comparable savings occur for incidence matrices of graphs. Row and column weights at most three do not imply this restriction.

All conversions here are given the equations. Recovering a suitable system from an approximating circuit alone would require a separate algorithmic argument. The sparse sampler generates the target checks. It need not find or certify a small approximation.

\appendix
\section{Exact gate and wire costs}\label{sec:prices}

We now refine Theorem~\ref{thm:exact} for binary ANDs and arbitrary fan-in ORs. Condition on free variables as in its proof, and take $n_+\ge2$. On a comb with a fixed coordinate order, the quantity $B(T)$ below equals the expansion index $|E_{\rm tr}|-|V_{\rm tr}|+1$ of the minimal conventional trellis of the restricted code. Two live prefix syndromes have disjoint, nonempty sets of legal completions. Equal syndromes give the same completions. These are precisely the states of the minimal trellis in that order. At the first stage distinct bits reach distinct states since the column is nonzero. At each subsequent stage a branch is determined by the live prefix syndrome and next bit. The counts of branches and states reached are $h_v$ and $z_v$. Translation to a linear code only relabels branches. For minimality of the expansion index at a fixed order see~\cite[Theorem~14]{VK}. Our comparison allows arbitrary decomposable circuits.\par
Let $\lambda=\sum_{i\in U}|\pi_i C|$ be the number of live literal signs, where $\pi_i$ is projection onto coordinate $i$. Let $z_v=z_{I_v\cup J_v}$, $h_v=h(I_v,J_v)$ and $\delta_v=\one_{\{h_v>z_v\}}$. Write
\[
 \begin{aligned}
 P(T)&=\sum_v h_v, & B(T)&=\sum_v(h_v-z_v),\\
 G(T)&=\lambda+\sum_v(h_v+\delta_v z_v), &
 E(T)&=\sum_v(2+\delta_v)h_v .
 \end{aligned}
\]
All sums are over internal vertices. For a circuit, $P$ counts AND gates and $B$ sums $f-1$ over OR gates of fan-in $f\ge1$, the number of binary OR operations after expansion. $G$ counts all gates, including literals and constants, and $E$ counts wires before OR expansion. Constants are separate from OR gates. The canonical construction of Lemma~\ref{lem:synth} realizes the four displayed costs, since each live state has exactly $h_v/z_v$ child pairs.

\begin{theorem}\label{thm:prices}
For any nonnegative linear combination of $P,B,G,E$, the minimum over exact DNNFs equals the minimum of the corresponding tree expression. A structured deterministic DNNF attains that value. Given an exact input circuit and nonnegative rational prices, one can achieve no greater cost in polynomial time.
\end{theorem}

\begin{proof}
Use the simplified circuit and the distribution on traces from the proof of Theorem~\ref{thm:exact}. Simplification never increases a cost. In particular the circuit has no remaining constants. The literal count is at least $\lambda$, since every true word tests every essential coordinate. Let $q_g$ be the probability of visiting $g$ and $q_{gi}$ the probability of using its wire to child $i$. For a gate of scope $D_g$ with $m_g$ local models put
\[
 \rho_g=m_g/K_{D_g},\qquad
 u_g=q_g z_{D_g}/\rho_g,\qquad
 u_{gi}=q_{gi}z_{D_i}/\rho_i .
\]
All local models have one label, so $0<\rho_g\le1$. Each has at most $K_{\overline{D_g}}$ completions. Hence $0\le u_g\le1$ and $0\le u_{gi}\le u_i\le1$. The incoming $u_{gi}$ at $i$ sum to $u_i$ for nonroot $i$, because a trace visits it at most once.

For a function $F$ define the change at $g$ by
\[
 \Delta_F(g)=\sum_i u_{gi}F(\rho_i)-u_gF(\rho_g).
\]
With $F_B(x)=1-x$ and $F_G(x)=\min(x,1-x)$ these changes sum to zero over the circuit. The incoming terms cancel and $\rho_{\rm root}=1$. Leaves also have $\rho=1$. Write $\Delta_B,\Delta_G$ for the two changes.

At an OR of fan-in $f$ all scopes agree, so $\sum_i u_{gi}\rho_i=u_g\rho_g$. Since $\rho_g\le\sum_i\rho_i$, some $u_{gi}\le u_g$. Consequently
\[
 \Delta_B=\sum_i u_{gi}-u_g\le f-1,\qquad
 \Delta_G\le\sum_i u_{gi}\rho_i=u_g\rho_g\le1.
\]
At a binary AND set $h=h_v$, $z=z_{D_g}$ and $w=\rho_1\rho_2$. The product of the two model counts gives
\[
 \rho_g=wz/h,\qquad q_g h=u_g w,\qquad
 u_{gi}\le u_g w/\rho_i .
\]
For the last inequality use $q_{gi}=q_g$ and $z_{D_i}\le h$, since every live child label occurs in a live pair. For either potential the outgoing sum is at most
\[
 u_g\bigl(\rho_2(1-\rho_1)+\rho_1(1-\rho_2)\bigr)
 \le u_g(1-w).
\]
Hence $q_g(h-z)+\Delta_B\le0$. If $h>z$, then $h/z$ is a power of two greater than one, giving $\rho_g\le1/2$ and $u_g F_G(\rho_g)=q_g z$. If $h=z$, the potential is nonnegative. In both cases
\[
           q_g(h+\delta_v z)+\Delta_G\le u_g\le1.
\]
Summing yields expected bounds for $B$ and $G$, after adding the necessary literal signs to $G$. On the canonical tree $E=G-\lambda+B+P$. On the reduced circuit with $\lambda'$ input gates, $E=G-\lambda'+B+P$. The preceding bound for internal gates is $\E[G(T)-\lambda]\le G-\lambda'$. Thus the expected wire bound also follows.

For any fixed prices, some trace costs at most the weighted expectation. The dynamic program adds the corresponding local costs instead of $h_v$, ignoring the tree-independent literal term. For all zero prices minimize $P$. Otherwise rescale the largest price to one. The corresponding cost of the chosen tree is at most the sum of input costs. Even a bound on $B(T)$ alone ensures polynomial output size. If $h_v>z_v$, then $h_v\le2(h_v-z_v)$. Otherwise $h_v=z_v$ is at most the parent's transition count, or one at the root. Hence $P(T)\le(n_+-1)\max(1,2B(T))$. This gives the algorithmic assertion.
\end{proof}

In particular, choosing $G+E$ gives equality of the optimal gate-plus-wire sizes for general and structured deterministic DNNFs with binary products. For unrestricted products the optima agree up to a constant by binarization. The conclusion is that for each fixed price vector there exists an attaining tree. The argument does not assert simultaneous optimality for all price vectors.

\section{An entropy bound for arbitrary overlapping products}
\label{sec:entropy-upper}

Let $\sigma(x)=Hx$, $C=\sigma^{-1}(b)$, $M=|C|$. Let $A$ be a
nonempty set of accepted words and put $a=|A|$, $L=|A\cap C|>0$,
$p=L/M$ and $\theta=L/a$. All vector sums in this section use binary
addition, and all logarithms and Shannon entropies use base two.
Write $\mathsf H$ for entropy. We use its chain rule, concavity and
the fact that conditioning does not increase entropy. We also use the
following form of the nonnegativity of relative entropy. For any finite
random variable $Z$ and positive weights $w$ on its support,
\[
 \mathsf H(Z)+\mathbb E\log w(Z)\le
 \log\sum_{z\in\operatorname{supp}Z} w(z).
\]
This follows from Jensen's inequality applied to $w(Z)/\Pr[Z]$.

\paragraph{One exceptional set for all partitions.}
Define $f(d)=|\{y\in A:\sigma(y)=d\}|$ and for each $x\in C$ let
\[
 V(x)=\frac{1}{a^2}
       \sum_{\substack{y_1,y_2,y_3\in A\\y_1+y_2+y_3=x}}
       \frac{a}{f(\sigma(y_3))}.
\]
Each denominator is positive. For fixed $y_1,y_2$ a triple summing to
a member of $C$ requires $\sigma(y_3)=b+\sigma(y_1)+\sigma(y_2)$.
The sum of its weights over all possible third words is either zero or $a$.
Hence
\[
 \sum_{x\in C} V(x)\le a,\qquad
 B=\{x\in A\cap C:V(x)\le 2/\theta\},\qquad |B|\ge L/2 .
\]
Indeed, the nonnegative weights sum to at most $a$, so at most $a\theta/2=L/2$ true positives can exceed the cutoff. This choice of $B$ depends only on the accepted set and the equations.

\paragraph{A local entropy estimate.}
For a probability distribution $\mu$ on a finite binary vector space, take
a maximum entropy quadruple $(X,Y,Z,W)$ with all four marginals $\mu$
and $X+Y+Z+W=0$. Such distributions exist, for example by taking all
four entries equal. A maximizer exists by compactness, and by averaging
over permutations we may take it symmetric. Write
\[
 h_0=\mathsf H(X),\qquad e=\mathsf H(X,Y,Z,W),\qquad d=3h_0-e\ge0 .
\]
Only three entries are needed to determine the fourth.
All these parameters refer to a symmetric maximizer.

For a fixed coupling $(U,V)$, the expression in braces below is the entropic additive energy~\cite[Section~3]{GO}, \cite[Section~2.2, eqs.~(18)--(19)]{LG}. Goh~\cite[p.~2]{GO} traces the conditional-copy construction to Gowers, Green, Manners and Tao. Here we optimize over couplings of $\mu$ with itself. In characteristic two,
\[
 e=\max_{U,V\ \mathrm{with\ marginals}\ \mu}
        \{2\mathsf H(U,V)-\mathsf H(U+V)\}.
\]
Indeed, given a coupling, sample two conditionally independent copies of the pair given its sum. This yields a zero-sum quadruple with the indicated entropy. Conversely, in a symmetric maximizer the sums of the two pairs coincide, and conditional subadditivity gives the reverse inequality. The maximum here permits dependent pairs.

\begin{lemma}\label{lem:local-entropy}
For a symmetric maximizer write $s=\mathsf H(Y+Z)$, $m=s-h_0$ and $n=\mathsf H(Y\mid X)$. Then $2n=e+s-2h_0$, and for any function $F$ from the local space to itself,
\[
                  \mathsf H(Y+F(X))\ge h_0-m .
\]
This holds also for a random shift conditionally independent of $(Y,Z,W)$ given $X$.
\end{lemma}
\begin{proof}
Set $D=Y+Z=X+W$. Given $D$, the two pairs $(X,W)$ and $(Y,Z)$ are independent. Indeed we could draw them independently given $D$ while preserving their pair marginals and the zero-sum condition. Any conditional dependence would contradict maximal entropy. Therefore
\[
 e=s+2\mathsf H(Y\mid D),\qquad
 \mathsf H(X,W)=s+\mathsf H(Y\mid D)=(e+s)/2 .
\]
This gives the identity for $n$. We next couple two copies. Write
$U=Y+F(X)$, draw $U$ first, and then draw independent copies of the
quadruple conditional on this common $U$. Mark the second copy by primes.
Let $J=(X,X')$, $P=(Z,Z')$ and $Q=(W,W')$. These variables determine
both quadruples, and $U$ is a function of either quadruple. Consequently
\[
 \mathsf H(J,P,Q)=2e-\mathsf H(U).
\]
Given $J$, the variable $R=Z+Z'$ is a function of $P$ and also a
function of $Q$, since
$Z+Z'=W+W'+X+X'+F(X)+F(X')$.
Exchanging $Z$ and $W$ in each copy preserves its law and the conditioning value $U=Y+F(X)$. The simultaneous exchange fixes $J$ and interchanges $P,Q$, so their conditional laws given $J$ coincide. Hence
\[
 \mathsf H(P,Q\mid J)\le
           2\mathsf H(P\mid J)-\mathsf H(R\mid J).
\]
Now draw a second conditionally independent copy $P^*$ of $P$ given
$(J,R)$. Its two entries sum to $R$ as well, so the four entries of
$(P,P^*)$ form a zero-sum quadruple with the required marginals. By
maximality of $e$ and the chain rule,
\[
 \begin{aligned}
 e&\ge\mathsf H(P,P^*)\\
  &=\mathsf H(J)+2\mathsf H(P\mid J)-\mathsf H(R\mid J)
                   -\mathsf H(J\mid P,P^*)\\
  &\ge\mathsf H(J,P,Q)-2\mathsf H(X\mid Z)
   =2e-\mathsf H(U)-2\mathsf H(X\mid Z).
 \end{aligned}
\]
The last bound uses
\[
 \mathsf H(J\mid P,P^*)\le \mathsf H(J\mid P)
 \le \mathsf H(X\mid Z)+\mathsf H(X'\mid Z')=2\mathsf H(X\mid Z).
\]
Thus $\mathsf H(U)\ge2h_0-s=h_0-m$, using
$2\mathsf H(X\mid Z)=e+s-2h_0$.

For a random shift $T$ of the indicated type, sample an independent table $(T_x)_x$ whose row $x$ has the conditional law of $T$ given $X=x$ (choose any law on null rows). The table is independent of the quadruple. The value $T_X$ realizes the required joint law by conditional independence. For every fixed table the deterministic estimate applies. Conditioning on the table and averaging therefore gives the same lower bound.

\end{proof}

\begin{lemma}[Two blocks]\label{lem:cross}
Let $U_i,U_\ell$ be arbitrarily correlated words on two blocks. Write $e_i,e_\ell$ for the maximum quadruple entropies of their respective marginals. Let $k_i,k_\ell$ be the base-two logarithms of the sizes of the kernels of their syndrome maps $\sigma_i,\sigma_\ell$. For $V=\sigma_i(U_i)+\sigma_\ell(U_\ell)$,
\begin{equation}\label{eq:cross-energy}
 2\mathsf H(U_i,U_\ell)-\mathsf H(V)
 \le \tfrac12(e_i+e_\ell+k_i+k_\ell).
\end{equation}
\end{lemma}
\begin{proof}
Draw $(U_i',U_\ell')$ independently from the same conditional law given $V$. Put $P_j=(U_j,U'_j)$ and $R_j=U_j+U'_j$ for $j=i,\ell$. Then $D=\sigma_i(R_i)=\sigma_\ell(R_\ell)$ is a function of either pair. Thus
\[
  2\mathsf H(U_i,U_\ell)-\mathsf H(V)
   =\mathsf H(P_i,P_\ell)
   \le \mathsf H(P_i)+\mathsf H(P_\ell)-\mathsf H(D).
\]
For each $j$ independently resample $P_j$ conditional on its raw sum $R_j$. The original and resampled pairs give an admissible zero-sum quadruple. Hence
\[
       e_j\ge2\mathsf H(P_j)-\mathsf H(R_j)
             \ge 2\mathsf H(P_j)-\mathsf H(D)-k_j .
\]
Adding these inequalities proves the lemma.
\end{proof}

\begin{lemma}[Weighted triple estimate]\label{lem:entropy-box}
For a partition $(I_1,I_2,I_3)$ of the variables, put
$K_j=2^{|I_j|-\operatorname{rank} H_{I_j}}$,
$K=K_1K_2K_3$ and $h=M/K$.
Every Cartesian product $Q=Q_1\times Q_2\times Q_3\subseteq A$ satisfies
\[
 \frac{|B\cap Q|}{a}\le
 \left(\frac{2}{\theta}\right)^{9/56}
 \left(\frac{ah}{M}\right)^{-65/168}.
\]
Empty variable blocks are allowed.
\end{lemma}
\begin{proof}
Assume $T=B\cap Q$ is nonempty and let $X$ be uniform on $T$.
Write $X_j=X_{I_j}$ for its three local words. Apply
Lemma~\ref{lem:local-entropy} to each marginal $\mu_j$ of $X_j$ and
denote its parameters by $h_j,e_j,d_j,s_j,m_j,n_j$. Put
\[
 k_j=\log K_j,\qquad k=\log K,\qquad
 u=\sum_j h_j-k,\qquad \tau=\log(|T|/K),\qquad
 d=\sum_j d_j.
\]
First we claim
\begin{equation}\label{eq:entropy-loss}
                        d\le 4u-6\tau.
\end{equation}
To prove this claim, put $\sigma_j(z)=H_{I_j}z$. The variable $V_3=\sigma_3(X_3)$ is determined by $(X_1,X_2)$ since $\sigma(X)=b$. Thus $\mathsf H(V_3)\ge h_3-k_3$ and
\[
\begin{aligned}
  \log |T|&\le\mathsf H(X_1,X_2)+h_3-\mathsf H(V_3)\\
           &\le(e_1+e_2+k_1+k_2)/4+h_3-\mathsf H(V_3)/2\\
           &\le(e_1+e_2+k_1+k_2)/4+(h_3+k_3)/2.
\end{aligned}
\]
The middle step applies Lemma~\ref{lem:cross} to the pair, whose syndrome sum differs from $V_3$ by $b$. Summing the three cyclic versions gives $6\log |T|\le\sum_j(e_j+h_j)+2k$ and proves~\eqref{eq:entropy-loss}.

Conditional on $X$, draw the three remaining entries of each maximizing
quadruple given its first entry $X_j$, independently across blocks.
Assemble the remaining entries into three full words $Y_1,Y_2,Y_3$ in
$Q$. Their sum is $X$. By construction
\[
 \mathsf H(Y_1,Y_2,Y_3\mid X)=\sum_j(e_j-h_j).
\]
Let $D=\sigma(Y_3)$. Fix a block $j$ and write $D=\sigma_j((Y_3)_{I_j})+R_j$.
Let $W_j$ be the restriction of $(Y_1,Y_2,Y_3)$ to $I_j$. Given $X$, this draw is independent of the two other draws, which determine $R_j$. Its law depends only on $X_j$. Averaging over the other entries of $X$ therefore gives, for each $w,r$,
\[
 \Pr[W_j=w,R_j=r\mid X_j]
 =\Pr[W_j=w\mid X_j]\Pr[R_j=r\mid X_j].
\]
Choose a complement to $\operatorname{im}\sigma_j$ in the syndrome space, let $\pi_j$ project along it and take a linear section $s$ of $\sigma_j$ on its image. Then $\pi_j\sigma_j=\sigma_j$ and
\[
  \pi_jD=\sigma_j\big((Y_3)_{I_j}+s(\pi_j R_j)\big).
\]
The lifted shift remains conditionally independent given $X_j$. By symmetry of the maximizing quadruple, $(Y_3)_{I_j}$ can play the role of $Y$ in Lemma~\ref{lem:local-entropy}. Since $\mathsf H(D)\ge\mathsf H(\pi_jD)$,
applying that lemma and then using that the syndrome map loses at
most $k_j$ bits of entropy, gives
$\mathsf H(D)\ge h_j-m_j-k_j$. Averaging over the three blocks gives
\begin{equation}\label{eq:first-D}
                 \mathsf H(D)\ge \tfrac13\sum_j (h_j-m_j-k_j).
\end{equation}

For the second bound put $U_i=(Y_3)_{I_i}$. Its conditional law given $X$ depends only on $X_i$. In particular
\[
 n_i=\mathsf H(U_i\mid X_i)=\sum_x\Prb[X_i=x]\mathsf H(U_i\mid X_i=x).
\]
Symmetry of the local maximizer gives $\mathsf H(X_i\mid U_i)=n_i$. The individual conditional entropies may vary with $x$.
Write $\bar e_i$ for the
average maximum quadruple entropy of these conditional marginals. Draw
a maximizing quadruple for the conditional marginal, forming a random
tuple $Z$ after mixing over $X_i$. Each of its four coordinates has marginal $\sum_x\Prb[X_i=x]\mathcal L(U_i\mid X_i=x)=\mu_i$. In particular $(Z_1,X_i)$ has the same law as $(U_i,X_i)$.
By data processing $\mathsf I(Z;X_i)\ge\mathsf I(Z_1;X_i)=h_i-n_i$. Hence
\[
 e_i\ge\mathsf H(Z)=\bar e_i+\mathsf I(Z;X_i)
           \ge\bar e_i+h_i-n_i ,
 \qquad
 4n_i-\bar e_i\ge h_i-\tfrac12 d_i+\tfrac32 m_i .
\]
Here $\mathsf I$ denotes mutual information and the last inequality
uses $2n_i=e_i+s_i-2h_i$.
Apply~\eqref{eq:cross-energy} for each conditioning value $X=x$ of positive probability. The two remaining local words are conditionally independent. Averaging the resulting inequalities replaces their conditional entropies and maximum quadruple entropies by the corresponding $n_i,\bar e_i$ and $n_\ell,\bar e_\ell$. This
gives
\[
  \mathsf H(\sigma_i(U_i)+\sigma_\ell(U_\ell)\mid X)
   \ge\tfrac12
       \sum_{a'\in\{i,\ell\}}(h_{a'}-d_{a'}/2+3m_{a'}/2-k_{a'}).
\]

For each $j$ form $D'$ by replacing $U_j$ in $D$ by $(Y_2)_{I_j}$,
keeping the other blocks $i,\ell$ fixed. The two syndromes have the same
law. Their sum has entropy at least $s_j-k_j$ because the other two
blocks cancel. Conditional on $X$ and the entire local quadruple at $j$,
the randomness in $D$ comes from the two remaining blocks alone, and
$D+D'$ is fixed. Since $(X_j,W_j)$ is the entire local quadruple, we have
\[
  \mathsf H(D\mid D+D')\ge\mathsf H(D\mid X,W_j)
  =\mathsf H(\sigma_i(U_i)+\sigma_\ell(U_\ell)\mid X)
\]
by conditional independence across blocks. Since $(D,D')$ and $(D+D',D)$ determine each other,
\[
 2\mathsf H(D)\ge \mathsf H(D+D')+\mathsf H(D\mid D+D')
      \ge s_j-k_j+
           \mathsf H(\sigma_i(U_i)+\sigma_\ell(U_\ell)\mid X).
\]
Averaging over the three choices of $j$ now yields
$\mathsf H(D)\ge\frac13\sum_j(h_j-d_j/4+5m_j/4-k_j)$.
Weighting this last bound by $4/9$ and~\eqref{eq:first-D} by $5/9$ gives
$\mathsf H(D)\ge u/3-d/27$.

Finally apply the relative entropy inequality conditionally on $X$
to the weights $a/f(\sigma(y_3))$ in $V(X)$, then use
$\mathbb E\log(a/f(D))\ge\mathsf H(D)$ because $f/a$ is a probability law and $f(D)>0$ almost surely as $Y_3\in A$.
With $v=\log(a/K)$ and $u\le \log(|Q|/K)\le v$, we get
\[
 \begin{aligned}
 \log(2/\theta)
 &\ge\mathbb E\log V(X)\\
 &\ge \sum_j(e_j-h_j)-2\log a+\mathsf H(D)\\
 &\ge \tfrac73 u-\tfrac{28}{27}d-2v\\
 &\ge \tfrac{56}{9}\tau-\tfrac{49}{27}u-2v\\
 &\ge \tfrac{56}{9}\log(|T|/a)+\tfrac{65}{27} v.
 \end{aligned}
\]
This is the desired bound. More generally, for $\kappa\ge2$ let
$B_\kappa=\{x\in A\cap C:V(x)\le\kappa/\theta\}$.
Taking $T=B_\kappa\cap Q$ changes only the upper bound on $\mathbb E\log V(X)$ to $\log(\kappa/\theta)$. Thus the same estimate holds with $B_\kappa$ in place of $B$ and $(\kappa/\theta)^{9/56}$ in place of $(2/\theta)^{9/56}$.
\end{proof}

\begin{theorem}[Entropy recompilation]\label{thm:entropy-recompile}
Under the conventions of Sections~\ref{sec:tree} and~\ref{sec:extract}, a DNNF of size $S$ accepting $A$ yields a structured deterministic DNNF
for $C$ of size
\[
 O\left(1+n_++\frac{S^{168/65}}{p\theta^2}\right).
\]
In particular a strong approximation of error $\varepsilon<1$ yields
size $O(S^{168/65}/(1-\varepsilon))$.
\end{theorem}
\begin{proof}
Fix one accepting trace for each word in $B$ and sample uniformly from $B$.
For each named split $i$ there is a three-factor box $Q_i\subseteq A$
on the full unpruned child scopes and their complement containing every
word using that name. Its table size $h_i$ is unaffected by pruning free
coordinates. Since $|B|\ge L/2=\theta a/2$ and $a/M=p/\theta$, Lemma~\ref{lem:entropy-box} gives
\[
 \Pr[i\text{ used}]
 \le \frac{2}{\theta}\left(\frac{2}{\theta}\right)^{9/56}
           (p h_i/\theta)^{-65/168}
 = 2^{65/56}(p\theta^2 h_i)^{-65/168}.
\]
At a gap location $f$, the cylinder through that wire has at most
$a2^{-r(D_f)}$ true words. Thus $\Pr[f\text{ used}]
\le 2\theta^{-1}2^{-r(D_f)}$.
Put $s=S+1$, $\eta=p\theta^2$. There are at most $s$ names and $s$
gap locations, so one trace satisfies
\[
 \eta^{65/168}\sum_{i\text{ used}} h_i^{65/168}
 +\theta\sum_{f\text{ used}}2^{r(D_f)}
 \le (2^{65/56}+2)s.
\]
On that trace the sum of table sizes of the named splits is at most
the $168/65$ power of the first unscaled sum. By disjointness of gaps,
the total internal gap cost is at most $4n_+$ plus twice the square of
the second unscaled sum. Its tree cost is therefore
$O(n_++s^{168/65}/\eta+s^2/\theta^2)$. Since $s\ge1$, $p\le1$ and $168/65>2$, we have $s^2/\theta^2\le s^{168/65}/\eta$. The minimum-cost trace algorithm
does at least as well and the synthesis lemma gives the stated size.
For strong error one has $p\ge1-\varepsilon$, $\theta>1/2$ and $n_+\le S$.
\end{proof}

\section{Sharp dependence for deterministic input}\label{sec:sharp}

The loss in $p$ and $\theta$ in the deterministic bound can occur even when the input already respects one variable tree. The inner code $E$ below is the binary sparse tetrahedron~\cite[Example 2.14]{BSS}. For intersecting codes see also~\cite{CL}. Separated monomials~\cite{SN} and circuits without zero paths~\cite{KUZ} provide earlier exact lower bounds in related models. Our comparison uses the particular outer and inner approximations and their dependence on both parameters.

\begin{proposition}\label{prop:sharp}
For every $k\ge3$ and nonnegative integers $\ell,r$ with $\ell+2r\le k$, there are a binary linear target $C$ and a structured deterministic DNNF accepting $A$ with
\[
  M=2^{2k},\qquad p=2^{-\ell},\qquad \theta=2^{-r},
  \qquad S=O(Mp\theta^2).
\]
Every exact DNNF for $C$ with binary ANDs has at least $M$ AND gates. In particular the size increase by a factor $1/(p\theta^2)$ is necessary up to a constant on this family.
\end{proposition}
\begin{proof}
For $u\in\F^k$, let $E(u)$ list the $k$ entries of $u$ and their $\binom{k}{2}$ pairwise XORs. Set
\[
  C=\{(E(x),E(y),E(x+y)):x,y\in\F^k\}.
\]
It is a linear code of dimension $2k$, so a check matrix exists by elimination. Two nonzero words of the inner code $E$ have intersecting supports. If their inputs have disjoint supports, the XOR of one position from each support is one in both words. Otherwise an original position suffices. Every nonzero word of $C$ is nonzero in at least two of the three groups. Thus any two nonzero words of $C$ have intersecting supports. No single coordinate supports a nonzero word.

Orient each edge of any variable tree toward the side supporting a nonzero codeword if such a side exists, and arbitrarily otherwise. At most one side can do so. At a sink all incident components support only the zero word. A leaf cannot be a sink, since imposing zero at a single coordinate leaves a nontrivial subspace. At an internal sink the three parts of~\eqref{eq:h} therefore have $K_I=K_J=K_R=1$. At a root sink the exterior is empty, with the same conclusion. Indeed $K_I$ counts the codewords supported on $I$ for a homogeneous target. Thus $P(T)\ge M$ on every tree, and Theorem~\ref{thm:exact} proves the lower bound.

Choose subspaces $W\subseteq V\subseteq\F^k$ of dimensions $r$ and $k-\ell$, respectively, and define
\[
 A=\{(E(x),E(y),E(x+y+w)):x\in V,\ y\in\F^k,\ w\in W\}.
\]
The representation is injective in $(x,y,w)$, and membership in $C$ requires $w=0$. Hence $|A|=2^{2k-\ell+r}$ and $|A\cap C|=2^{2k-\ell}$, as desired.

For each group build a gate for each encoded word, with total size $O(2^k)$ per group. To see the bound, divide the $k$ input positions into three nearly equal chunks. Partition the output coordinates into at most six blocks by the one or two chunks on which each depends. Each block realizes at most $2^{2\lceil k/3\rceil}$ patterns. Use a fixed tree to describe each pattern by a conjunction of literals. This costs $O(k^2 2^{2\lceil k/3\rceil})=O(2^k)$ over all blocks. Assemble a full word by a constant number of binary products on a fixed tree of blocks.

Within each group take disjoint ORs over words belonging to the same coset of $W$. Write $G_i(B)$ for the gate recognizing the encodings of coset $B$ in group $i$. Use the circuit
\[
 \bigvee_{\substack{B\in V/W\\D\in\F^k/W}}
       \bigl((G_1(B)\land G_2(D))\land G_3(B+D)\bigr).
\]
The first two groups uniquely determine the two cosets, and the last condition is exactly the required slack $w\in W$. The number of terms is $2^{2k-\ell-2r}=Mp\theta^2$. All products respect a common tree. Since $\ell+2r\le k$, this count dominates the cost of the local tables.
\end{proof}

Thus the joint dependence on $p,\theta$ is attained on the stated dyadic family with $p\theta^2\ge 2^{-k}$. Here $|A\diff C|/M=1+p(\theta^{-1}-2)$. In the subfamily $r=0$ we have an inner approximation with $1-\eps=p$, so the deterministic dependence on $1-\eps$ in Theorem~\ref{thm:strong} is tight. The cases $r\ge1$ illustrate why positive overlap extends the range of the result.

\section{The cost of false-positive multiplicity}\label{sec:trace-sharp}

The polynomial gap in Section~\ref{sec:gap} concerns the size $S$. We can answer a different question up to a constant factor. How much does a bound on the number of accepting computations limit the cost of recompilation?

For a nonnegative integer $B$ and $0\le\eps<1$, let $R(B,\eps)$ be the supremum of $D(C)/S$ over all nonempty binary affine targets $C$ and size-$S$ DNNFs of strong error at most $\eps$ having at most $B$ accepting traces on each false positive. We impose no bound on true words.

\begin{theorem}[Worst-case cost at bounded ambiguity]\label{thm:trace-sharp}
With absolute implicit constants,
\[
                 R(B,\eps)=\Theta\left(\frac{(1+B\eps)^2}{1-\eps}\right).
\]
The lower bound holds with at most one accepting trace on every true word.
\end{theorem}
\begin{proof}
Put $F=|A\setminus C|$. As shown after~\eqref{eq:small}, $F/M\le p\eps$. Since $L=pM>0$, this gives $F/L\le\eps$. Hence $F_*/L\le B\eps$ and $p\ge1-\eps$. The upper bound follows from~\eqref{eq:packets}, synthesis and $n_+\le S$. For $B\eps\le8$ the lower bound follows from the inner approximations of Proposition~\ref{prop:sharp}, choosing the smallest dyadic power $p$ at least $1-\eps$. Then $p<2(1-\eps)$ and there are no false positives.

\paragraph{Parameters for the lower bound.}
We use local notation for the construction in this appendix. In particular, $N$ counts cylinders and $n$ denotes the length of the encoded words.
Suppose $B\eps>8$. Choose $B'=2^t$ the largest power of two at most $B$. Let $q=2^r$ be the largest power of two at most $\min(B'/2,1+\eps B')$. Then $2\le q\le B'/2$ and $q=\Omega(1+B\eps)$. We will give an approximation with
\[
        L=pM,\qquad F/L=(q-1)/B',\qquad S=O(pM/q^2),
        \qquad D(C)=\Omega(M).
\]
Here $p=2^{-d}$ is the smallest dyadic power at least
$(1-\eps)/(1-(q-1)/B')$. This fraction is at most one, so $d\ge0$. Also $p\le4(1-\eps)$. The strong error is then $1-p+p(q-1)/B'\le\eps$, and the claimed lower bound follows from these estimates.

\paragraph{Two precedents for the construction.}
Consider the dyadic case $2^t\mid n$ of the construction in~\cite[ECCC version, Section 6, Lemma 6.1 and proof of Theorem 6, p.~13]{BT}. Its error $2^{-t-1}$ under the uniform distribution on all inputs corresponds to strong error $2^{-t}$ relative to the odd words. Index equal blocks by $\mathbb F_2^t$ and choose one even-parity half for each of the $t$ index bits. On an odd word exactly one choice works in every pair of halves. On an accepted even word both choices work in every pair. Since the assignment to the chosen union specifies one term, this gives one accepting term on true positives and $2^t$ on accepted false positives. This observation follows from their construction. The parity target alone has a linear exact circuit. We also use the even-characteristic variant of Dvir's Kakeya construction obtained by Saraf and Sudan with Swastik Kopparty~\cite[Section 3, proof of Theorem 7, pp.~378--379]{SS}. For nonzero $s$, dividing $z+sz^2$ by $s$ gives precisely the coordinate map $z^2+s^{-1}z$. We combine this incidence count with an encoding that enforces a large exact cost.

\paragraph{A field construction.}
Use $\mathbb F_q$ as an $r$-dimensional binary vector space, fixing a binary basis. At each position $i\in V=\mathbb F_q^t$ place a triple of field symbols. Call these the main symbols. Give \emph{each} main symbol $a=6(t+d+1)$ private additional field symbols. The total number of field symbols is $m=3q^t(1+a)$. Finally add $d$ independent bits. Write $s_i$ for the sum within the main triple at $i$, and put
\[
 s=\text{sum of all }m\text{ field symbols},\qquad c=\sum_{i\in V} i\,s_i\in V.
\]
The target requires $s=0$ and allows every choice of the $d$ bits. Under the injective binary linear encoding below it has $M=2^d q^{m-1}$ words.

Start from the true messages whose $d$ extra bits are all zero. For each, choose $i=c^2$, with the square taken coordinatewise, and free the main triple at $i$ while retaining all other symbols and bits. Call the encoded set so obtained a cylinder. With the exterior fixed, truth determines $s_i$ and hence $c$. The $q^2$ true words of a chosen cylinder therefore all choose that cylinder. They lie in no other one. There are exactly $N=pM/q^2=q^{m-3}$ distinct cylinders.

For a resulting message of slack $s$ the new statistic is $c'=c+s c^2$. Conversely, given a message with the extra bits zero, each solution of this equation specifies a cylinder containing it. Indeed one can add $s$ to one symbol of the main triple at $c^2$ to recover a true centre with statistic $c$. Distinct solutions specify distinct positions by injectivity of squaring. For $s\ne0$, the binary linear map $z\mapsto z+sz^2$ on $\mathbb F_q$ has kernel $\{0,1/s\}$. On $V$ the coordinatewise map has kernel of size $2^t=B'$. Thus every accepted false word lies in exactly $B'$ cylinders. Counting incidences gives
\[
          L=Nq^2,\qquad B' F=N(q^3-q^2)=(q-1)L.
\]

\paragraph{The encoding and its exact cost.}
Include all raw bits and their pairwise XORs with the following exceptions. Omit XORs between distinct symbols in the same main triple, and between each main symbol and any of its own private symbols. Pairs of bits within the same symbol are always included, as are all pairs involving the $d$ extra bits.

Two nonzero true messages sharing a nonzero symbol have intersecting encoded supports by the tests within that symbol. A shared nonzero raw bit suffices as well. If the raw supports are disjoint and one uses an extra bit, an XOR involving this bit detects both. In the remaining case each message uses at least two nonzero field symbols since its sum is zero. Avoiding every shared XOR would require a $K_{2,2}$ among the omitted symbol pairs. This is impossible since the omission graph consists of disjoint triangles with private leaves. The true code thus has intersecting supports. A single nonzero field bit violates the sum equation, and a single nonzero extra bit also activates an XOR with a field bit. Hence there is no codeword of weight one. The sink argument of Proposition~\ref{prop:sharp} gives the required lower bound $D(C)=\Omega(M)$.

\paragraph{The approximating circuit.}
For each position $i$, form three scopes. Assign every encoded coordinate using a symbol in its main triple to that symbol's scope. It cannot touch another symbol of that triple or any of the chosen symbol's private symbols. Assign each remaining coordinate to a scope whose private symbols it avoids. Such a scope exists because the three private sets are disjoint and each coordinate reads at most two symbols.

For each $i$, scope and assignment to its at most $m-3-a$ visible external symbols, precompute the disjunction of the $q$ patterns obtained by varying the local main symbol. The target allows all $2^d$ settings of the extra bits, but every selected cylinder fixes them to zero. They add no table index. We test each extra bit and every XOR involving it at the prescribed value. The patterns are disjoint since their raw bits are present. Conjunctions of literals suffice. For $u=mr+d$ raw bits there are $n\le u+\binom{u}{2}\le u^2$ encoded coordinates. The table cost including wires is
\[
               O(q^t n q^{m-2-a})=O(N).
\]
Indeed $q^t n q^{1-a}=O((1+a)^2 r^2 q^{3t+1-a})$ is bounded by an absolute constant, using $r\le t$ and $a=6(t+d+1)$. For each selected cylinder, conjoin its three table outputs with two binary ANDs and feed the result to one common OR. The four AND inputs and the OR input add five wires per cylinder, including all fan-out from the tables. The total size is $O(N)$. The only possible overlap is at the final OR, so the incidence counts are exactly the trace counts.
\end{proof}

In this construction $1+F_*/L=q$. The example shows why bounding only the number of accepting traces on true positives cannot replace a bound on false-positive multiplicity.

% BEGIN REPRODUCTION NOTE
\section*{Reproducibility}
The \href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/affine-dnnf-v1.0.0/affine-dnnf-reproducibility}{GitHub reproduction package} (version \texttt{affine-dnnf-v1.0.0}) contains nine Python checks and their expected outputs. The checks use rational arithmetic to verify the exponent bounds for both parameter choices in Theorem~\ref{t:main}. They also test tree costs, trace multiplicities, coordinate splits and the weighted triple estimate on finite examples. To run all nine checks, use \texttt{python -B run\_checks.py} in the package directory.

% END REPRODUCTION NOTE

\medskip
\noindent{\small\sffamily\color{grey}This preprint has not been peer reviewed.}

\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}

\bibitem{CM20}
A. de Colnet and S. Mengel.
\href{https://www.ijcai.org/proceedings/2020/0254.pdf\#page=5}{Lower bounds for approximate knowledge compilation}.
IJCAI, 2020.

\bibitem{thesis}
A. de Colnet.
\href{https://alexisdec.github.io/assets/pdf/thesis_deColnet.pdf\#page=74}{Hard Functions in Knowledge Compilation: from Lower Bounds to Applications}.
Doctoral thesis, Universit\'e d'Artois, 2022. Page references are to the linked author-hosted PDF.

\bibitem{DE}
DannyExperiments (GitHub username).
\href{https://doi.org/10.5281/zenodo.24571970}{Strong approximation of Tseitin codes without determinism}.
Research manuscript, 2026. \href{https://github.com/DannyExperiments/strong-approximation-tseitin-dnnf/releases/tag/v1.0.0}{Version 1.0.0}, commit \texttt{ddbc22e}. DOI \texttt{10.5281/zenodo.24571970}. See also the \href{https://github.com/DannyExperiments/strong-approximation-tseitin-dnnf/blob/v1.0.0/paper/manuscript.tex\#L76-L118}{affine result in the source}.

\bibitem{Fo03}
G.~D. Forney, Jr.
\href{https://doi.org/10.1109/TIT.2003.813558}{Codes on graphs: constraint complexity of cycle-free realizations of linear codes}.
IEEE Transactions on Information Theory 49(7), 1597--1610, 2003.

\bibitem{K1}
N. Kashyap.
\href{https://arxiv.org/pdf/0711.1383\#page=10}{On minimal tree realizations of linear codes}.
IEEE Transactions on Information Theory 55(8), 3501--3519, 2009. See also arXiv:0711.1383.

\bibitem{K2}
N. Kashyap.
\href{https://arxiv.org/pdf/0805.2199\#page=7}{Constraint complexity of realizations of linear codes on arbitrary graphs}.
IEEE Transactions on Information Theory 55(11), 4864--4877, 2009. See also arXiv:0805.2199.

\bibitem{JS}
M. Jerrum and M. Snir.
\href{https://snir.cs.illinois.edu/listed/J7.pdf\#page=13}{Some exact complexity results for straight-line computations over semirings}.
Journal of the ACM 29(3), 874--897, 1982.

\bibitem{BCMS}
S. Bova, F. Capelli, S. Mengel and F. Slivovsky.
\href{https://ijcai.org/proceedings/2016/0147.pdf}{Knowledge compilation meets communication complexity}.
IJCAI, 2016.

\bibitem{CM21}
A. de Colnet and S. Mengel.
\href{https://arxiv.org/pdf/2103.09609\#page=16}{Characterizing Tseitin-formulas with short regular resolution refutations}.
\href{https://doi.org/10.1613/jair.1.13521}{Journal of Artificial Intelligence Research 76, 265--286, 2023}. See also arXiv:2103.09609.

\bibitem{BS}
S. Bova and S. Szeider.
\href{https://arxiv.org/abs/1701.04626}{Circuit treewidth, sentential decision, and query compilation}.
PODS 2017, 233--246. See also arXiv:1701.04626.

\bibitem{TDD}
F. Capelli, Y. Choi, S. Mengel, M. Mu\~noz and G. Van den Broeck.
\href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol377-sat2026/html/LIPIcs.SAT.2026.10/LIPIcs.SAT.2026.10.html}{A canonical generalization of OBDD}.
SAT, LIPIcs 377, article 10, 2026.

\bibitem{FR}
A. de Colnet and S. Szeider.
\href{https://arxiv.org/pdf/2611.10842}{Factor rank: A canonical algebraic generalization of tree decision diagrams}.
arXiv:2611.10842, 2026.

\bibitem{MS}
M. Sauerhoff.
\href{https://eccc.weizmann.ac.il/report/2000/058/download/\#page=3}{Approximation of Boolean functions by combinatorial rectangles}.
ECCC TR00-058, 2000.

\bibitem{MT}
F. Mazoit and S. Thomass\'e.
\href{https://www.labri.fr/perso/mazoit/pdfs/chapter_2007_Surveys_Comb.pdf\#page=2}{Branchwidth of graphic matroids}.
In \emph{Surveys in Combinatorics 2007}, London Mathematical Society Lecture Note Series 346, Cambridge University Press, 2007, pp.~275--286. The \href{https://doi.org/10.1017/CBO9780511666209.010}{publisher's catalogue} lists the chapter as \emph{Bandwidth of graphic matroids}.

\bibitem{MV}
S. Mengel and H. Vinall-Smeeth.
\href{https://arxiv.org/abs/2612.18629}{New Compilation Lower Bounds for Lineages}.
arXiv:2612.18629, 2026.

\bibitem{DH}
P. \v{D}uri\v{s}, J. Hromkovi\v{c}, S. Jukna, M. Sauerhoff and G. Schnitger.
\href{https://eccc.weizmann.ac.il/report/2001/066/download/\#page=7}{On multi-partition communication complexity}.
Information and Computation 194(1), 49--75, 2004. See also ECCC TR01-066.

\bibitem{DG}
D. Gavinsky.
\href{https://theoryofcomputing.org/articles/v017a008/v017a008.pdf\#page=7}{The layer complexity of Arthur--Merlin-like communication}.
Theory of Computing 17(8), 2021.

\bibitem{BT}
E. Blais and L.-Y. Tan.
\href{https://eccc.weizmann.ac.il/report/2013/051/download/\#page=13}{Approximating Boolean functions with depth-2 circuits}.
ECCC TR13-051, 2013. See also \href{https://doi.org/10.1137/14097402X}{SIAM Journal on Computing}, 2015.

\bibitem{LC}
J. Leland and Y. Choi.
\href{https://arxiv.org/pdf/2506.01281\#page=7}{On the hardness of approximating distributions with tractable probabilistic models}.
arXiv:2506.01281, 2025.

\bibitem{VP}
T. van Bremen and Y. Pote.
\href{https://arxiv.org/pdf/2612.05167}{DNFs and d-Ds are superpolynomially separated}.
arXiv:2612.05167, 2026.

\bibitem{IRS}
D. Itsykson, A. Riazanov and P. Smirnov.
\href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol236-sat2022/LIPIcs.SAT.2022.6/LIPIcs.SAT.2022.6.pdf\#page=13}{Tight bounds for Tseitin formulas}.
SAT, LIPIcs 236, article 6, 2022.

\bibitem{PD}
K. Pipatsrisawat and A. Darwiche.
\href{https://ics.uci.edu/~dechter/courses/ics-275a/fall-2010/project/Pipatsrisawat-AAAI-10.pdf\#page=3}{A lower bound on the size of decomposable negation normal form}.
AAAI, 2010.

\bibitem{AS}
A. V. Aho, Y. Sagiv, T. G. Szymanski and J. D. Ullman.
\href{https://doi.org/10.1137/0210030}{Inferring a tree from lowest common ancestors with an application to the optimization of relational expressions}.
SIAM Journal on Computing, 1981.

\bibitem{SSexp} M. Sipser and D. A. Spielman.
\href{https://cs-www.cs.yale.edu/homes/spielman/PAPERS/expandersIT.pdf}{Expander codes}. IEEE Transactions on Information Theory 42(6), 1996.

\bibitem{M} S. Mengel.
\href{https://arxiv.org/pdf/1604.06715\#page=5}{Parameterized compilation lower bounds for restricted CNF-formulas}.
arXiv:1604.06715, 2016.

\bibitem{Korshunov}
A.~D. Korshunov.
\href{https://doi.org/10.1070/RM2012v067n01ABEH004777}{Computational complexity of Boolean functions}.
Russian Mathematical Surveys 67(1), 93--165, 2012.

\bibitem{VK}
A. Vardy and F. R. Kschischang.
\href{https://doi.org/10.1109/18.556699}{Proof of a conjecture of McEliece regarding the expansion index of the minimal trellis}.
IEEE Transactions on Information Theory 42(6), 2027--2033, 1996.

\bibitem{GO}
M. K. Goh.
\href{https://arxiv.org/pdf/2406.18798v4\#page=9}{On an entropic analogue of additive energy}.
arXiv:2406.18798v4, 2026.

\bibitem{LG}
R. Li, L. Gavalakis and I. Kontoyiannis.
\href{https://arxiv.org/pdf/2506.20813\#page=6}{Entropic additive energy and entropy inequalities for sums and products}.
arXiv:2506.20813, 2025.

\bibitem{BSS}
M. Borello, W. Schmid and M. Scotti.
\href{https://arxiv.org/pdf/2406.04034\#page=7}{The geometry of intersecting codes and applications to additive combinatorics and factorization theory}.
Journal of Combinatorial Theory, Series A 214, 106023, 2025. See also arXiv:2406.04034.

\bibitem{CL}
G. Cohen and A. Lempel.
\href{https://doi.org/10.1016/0012-365X(85)90190-6}{Linear intersecting codes}.
Discrete Mathematics 56(1), 35--43, 1985.

\bibitem{SN}
C.-P. Schnorr.
\href{https://web.vu.lt/mif/s.jukna/tropical/schnorr.pdf\#page=4}{A lower bound on the number of additions in monotone computations}.
Theoretical Computer Science, 1976.

\bibitem{KUZ}
S. E. Kuznetsov.
\href{https://web.vu.lt/mif/s.jukna/tropical/Kuznetsov-null.pdf\#page=7}{Circuits composed of functional elements without zero paths in the basis $\{\land,\lor,\neg\}$}.
Izv. Vyssh. Uchebn. Zaved. Mat., no.~5, 56--63, 1981 (in Russian).

\bibitem{SS}
S. Saraf and M. Sudan.
\href{https://msp.org/apde/2008/1-3/apde-v1-n3-p03-s.pdf\#page=5}{An improved lower bound on the size of Kakeya sets over finite fields}.
Analysis \& PDE, 2008.
\end{thebibliography}
\end{document}